\documentclass{pcreport}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage{caption}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={An explicit immersion of RP6 in R7 (TR-2026-4)},pdfauthor={W\"oden Kusner}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\smin}{s_{\min}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\cross}{\boldsymbol{\times}}
\newcommand{\Kc}{K_{\mathrm c}}
\newcommand{\Ks}{K_{\mathrm s}}
\newcommand{\Kmax}{K_{\max}}
\DeclareMathOperator{\Hom}{Hom}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Qrows}{126}
\newcommand{\Qabssum}{63515}
\newcommand{\Qcolsums}{8672, 8960, 9984, 8697, 8323, 8088, 10791}
\newcommand{\Wrows}{210}
\newcommand{\Wabssum}{180558}
\newcommand{\Wcolsums}{27227, 26406, 23347, 26722, 26532, 33274, 17050}
\newcommand{\Erows}{209}
\newcommand{\Eabssum}{2478}
\newcommand{\Ecolsums}{349, 351, 366, 373, 349, 319, 371}
\newcommand{\Esha}{8cc3071114ffb6d029e40877980595a30fb5f90de92b646bcb0a0092c2faa4ed}
\newcommand{\Qsha}{82c9afca6a5af7280163d56ba89ac02d65fa8ff1688a30bb71fca233d555d213}
\newcommand{\Wsha}{2325f5252c00498f243ee5a3648ee1c1b59f3be7727e0653e2743bec7d25daf8}

\reportid{TR-2026-4}
\reportarea{Immersions of projective spaces}
\reportdate{31 December 2026}
\reportyear{2026}
\reportdoi{10.5281/zenodo.24173109}   
\reportstatus{Computer-assisted proof. Unrefereed. Corrections are issued as new reports, not by editing this one.}
\renewcommand\signatureaffil{Lawrence University, Appleton, Wisconsin\\ \texttt{woden.kusner@lawrence.edu}}

\title[An explicit immersion of $\RP^6$ in $\R^7$]{An explicit immersion of $\RP^6$ in $\R^7$}

\begin{document}
\begin{abstract}
We give an explicit immersion of the real projective space $\RP^6$ in $\R^7$. It is induced by a smooth
map $F_1\colon S^6\to\R^7$ with $F_1(-p)=F_1(p)$, built from a quartic polynomial map $Q\colon\R^6\to\R^7$, a
polynomial field $w$, and a single corrugation of frequency $N$ along the height of $S^6$; the
coefficients of $Q$ and $w$ are tabulated. For every $N\ge 512$ the map $F_1$ is an immersion. The proof
is computer assisted. We close with remarks on symmetry, on vertex bounds for simplicial immersions,
and on eversions of $S^6$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Boy \cite{Boy} immersed the real projective plane in $\R^3$, and Ap\'ery \cite[Sections~VII and~VIII]{Apery}
later gave such an immersion by three homogeneous quartic polynomials on $S^2$. In higher dimensions
existence is settled. For even $n$, Hirsch \cite[Theorem~7.2]{Hirsch} proved that $\RP^n$ immerses in
$\R^{n+1}$ if and only if $\RP^{n+1}$ is parallelizable, and this happens exactly for $n=0,2,6$; see
\cite[Section~5]{Eccles}, which refers to Adams \cite{Adams}. So $\RP^6$ is the only other
even-dimensional projective space that immerses in codimension one. The proof gives no formula.

We give one. An immersion of $\RP^6$ in $\R^7$ is the same thing as an immersion
$S^6\to\R^7$ that takes equal values at antipodal points. Let $Q$ and $w$ be the polynomial maps whose
coefficients are printed in Tables~\ref{tab:Q} and~\ref{tab:w}, and let $F_1\colon S^6\to\R^7$ be the map of
Definition~\ref{def:F1}; it depends on a real number $N>0$.

\medskip\noindent\textbf{Theorem~\ref{thm:main}.}
\emph{For every real $N\ge 512$, $F_1$ is a smooth immersion of $S^6$ in $\R^7$ with $F_1(-p)=F_1(p)$ for
all $p$. Hence it induces a smooth immersion of $\RP^6$ in $\R^7$.}
\medskip

The construction is as follows. Away from its two poles $(0,\dots,0,\pm1)$ the sphere $S^6$ is a product
$S^5\times(-1,1)$, with coordinates $(\theta,\tau)$: a point of $S^5$ and a height. A base map $F$ equals
the identity near the lower pole and the antipodal map near the upper pole, and in between it is
$F=\cos\alpha\,p+\sin\alpha\,r\,Q(\theta)$ with an angle $\alpha(\tau)$ that goes from $0$ to $\pi$. The
quartic $Q$ is such that $F$ immerses every latitude sphere $\{\tau=\text{const}\}$. The map $F$ itself is
not an immersion: it is singular where its derivative in $\tau$ is tangent to the image of the
latitude sphere. A ripple of frequency $N$ in $\tau$, of the kind used in the corrugation process of
Theilli\`ere \cite[Definition~7]{Theilliere} with the circular loops of \cite[Section~2.5]{Theilliere}, removes
these singular points. It needs a unit normal direction along which to oscillate, and that is what $w$
provides.

The proof has four ingredients (Section~\ref{sec:proof}): the latitude spheres are immersed; the normal
planes of their images carry a nowhere-zero field; the differential of $F_1$ is $M_0+R/N$, where $R$
does not depend on $N$ and the least singular value of $M_0$ has an explicit lower bound $s$, uniform in
the phase of the ripple (Lemma~\ref{lem:two}); and a computation over boxes shows $\norm{R}<512\,s$
everywhere. The first, second and fourth are computations in rigorous arithmetic, each checked by a second,
independent program (Section~\ref{sec:computer}). Section~\ref{sec:evidence} reports
numerical experiments. Section~\ref{sec:found} tells how $Q$ and $w$ were found, what symmetry an
immersion of $\RP^6$ can have, and which constructions were tried first. Section~\ref{sec:eversion}
relates the construction to eversions of $S^6$, and Section~\ref{sec:method} describes the use of AI tools.

\section{The map}\label{sec:map}

Table~\ref{tab:notation} at the end of the section lists the notation.

\subsection{Conventions and coordinates}\label{sec:coords}

We write $\R^7=\R^6\times\R$; the last coordinate is called the \emph{height}. The standard basis of
$\R^7$ is $\bu_1,\dots,\bu_7$, so $\bu_7=(0,\dots,0,1)$, and $\iota\colon\R^6\to\R^7$ is the inclusion
$\iota(y)=(y,0)$. Inner products and norms are Euclidean. For a matrix $M$ with at least as many rows
as columns, $\norm{M}$ is its largest and $\smin(M)$ its least singular value. $S^5\subset\R^6$ and
$S^6\subset\R^7$ are the unit spheres. The \emph{poles} of $S^6$ are $\pm\bu_7=(0,\dots,0,\pm1)$.

For $\tau\in[-1,1]$ put $r=r(\tau)=\sqrt{1-\tau^2}$. The map
\[
  S^5\times(-1,1)\to S^6\setminus\{\pm\bu_7\},\qquad (\theta,\tau)\mapsto p=(r\,\theta,\ \tau),
\]
is a diffeomorphism. All formulas below are written in the coordinates $(\theta,\tau)$ on $S^6$ minus its
poles: $\tau$ is the height of $p$, and $\theta\in S^5$ is the direction of its first six coordinates. Away
from the poles the antipodal map is
$(\theta,\tau)\mapsto(-\theta,-\tau)$ in these coordinates; it exchanges the two poles. A set $\{\tau=\text{const}\}$ is a \emph{latitude sphere}.

For $\theta\in S^5$, $\theta^\perp\subset\R^6$ is the tangent space of $S^5$ at $\theta$. A \emph{positive
basis} of $\theta^\perp$ is an orthonormal basis $t_1,\dots,t_5$ with $\det[\,\theta\ t_1\ \cdots\ t_5\,]=+1$.

\begin{remark}[Coordinates of the data files]\label{rem:files}
The coefficient files and the programs of this project list the coordinates of $\R^7$ in another
order, with the height in third place. If $x=(x_1,\dots,x_7)$ is a vector in the coordinates of this
report, the files hold
\[
  (x_1,\ x_2,\ x_7,\ x_3,\ x_4,\ x_5,\ x_6).
\]
Thus for $k=1,\dots,7$ component $k$ of this report is component $1,2,4,5,6,7,3$ of the files. The six
coordinates of $\theta$ are the same in both and are named \texttt{z1, z2, y0, y1, y2, y3} in the files.
This permutation of $\R^7$ is even, so determinants, and with them the sign conventions of
Section~\ref{sec:X}, are the same in both orders. Tables~\ref{tab:Q} and~\ref{tab:w} are printed in the order of
this report.
\end{remark}

\subsection{The step and the angle}

The step $\sigma\colon\R\to[0,1]$ is
\[
  \sigma(u)=\Bigl(1+\exp\frac{1-2u}{u(1-u)}\Bigr)^{-1}\ \ (0<u<1),\qquad \sigma(u)=0\ \ (u\le0),\qquad
  \sigma(u)=1\ \ (u\ge1).
\]
It is $C^\infty$, all its derivatives vanish at $0$ and at $1$, and $\sigma(1-u)=1-\sigma(u)$. The angle
$\alpha\colon[-1,1]\to[0,\pi]$ is
\[
  \alpha(\tau)=\pi\,\sigma\Bigl(\frac{\tau+0.8}{1.6}\Bigr).
\]
So $\alpha=0$ for $\tau\le-0.8$, $\alpha=\pi$ for $\tau\ge0.8$, and $\alpha(-\tau)=\pi-\alpha(\tau)$.

\subsection{The quartic \texorpdfstring{$Q$}{Q} and the base map \texorpdfstring{$F$}{F}}

For $a=(a_1,\dots,a_6)$ with non-negative integer entries and $y\in\R^6$ write
$\abs{a}=a_1+\dots+a_6$ and $y^a=y_1^{a_1}\cdots y_6^{a_6}$. The map $Q\colon\R^6\to\R^7$ is the quartic form
\[
  Q(y)=\frac{1}{100}\sum_{\abs{a}=4} Q_a\,y^a ,
\]
where $Q_a\in\Z^7$ is the row of Table~\ref{tab:Q} labelled $a$ ($126$ rows, $882$ integers). Being
homogeneous of degree $4$, $Q$ is \emph{even}: $Q(-y)=Q(y)$. Its differential at $y$ is $dQ_y\in\Hom(\R^6,\R^7)$, a
$7\times6$ matrix of cubic forms.

The \emph{base map} $F\colon S^6\to\R^7$ is
\begin{equation}\label{eq:F}
  F(p)=\cos\alpha(\tau)\ p+\sin\alpha(\tau)\ r(\tau)\ Q(\theta)\qquad\text{for } p=(r\theta,\tau),\ \abs{\tau}<1,
\end{equation}
and $F(\pm\bu_7)=-\bu_7$: both poles go to the lower pole.

\subsection{The field \texorpdfstring{$w$}{w}}

The map $w\colon\R^6\times\R\to\R^7$ is
\begin{equation}\label{eq:w}
  w(y,\alpha)=w^{(0)}(y)+\sin\alpha\ w^{(1)}(y)+\sin^2\!\alpha\ w^{(2)}(y)+\cos\alpha\ w^{(3)}(y)
  +\cos\alpha\sin\alpha\ w^{(4)}(y),
\end{equation}
where $w^{(0)},w^{(1)},w^{(2)}\colon\R^6\to\R^7$ are cubic forms and $w^{(3)},w^{(4)}\colon\R^6\to\R^7$ are
quadratic forms, $w^{(j)}(y)=\frac{1}{100}\sum_a w^{(j)}_a y^a$, with the rows $w^{(j)}_a\in\Z^7$ of
Table~\ref{tab:w} ($3\cdot56+2\cdot21=210$ rows, $1{,}470$ integers). Since cubic forms are odd and quadratic forms even,
\begin{equation}\label{eq:wodd}
  w(-y,\pi-\alpha)=-w(y,\alpha).
\end{equation}
Below, $w$ is evaluated only at $y=\theta\in S^5$ and $\alpha=\alpha(\tau)$.

\subsection{The matrix \texorpdfstring{$\Pi$}{Pi}, the cross product and the operation \texorpdfstring{$X$}{X}}\label{sec:X}

For $(\theta,\alpha)\in S^5\times[0,\pi]$ let
\[
  \Pi=\Pi(\theta,\alpha)=\cos\alpha\ \iota+\sin\alpha\ dQ_\theta\ \in\Hom(\R^6,\R^7),
\]
a $7\times6$ matrix with columns $\Pi_1,\dots,\Pi_6\in\R^7$. By \eqref{eq:F}, for $\alpha=\alpha(\tau)$
and $u\in\theta^\perp$ the derivative of $F$ at $p=(r\theta,\tau)$ along the latitude sphere in the direction
$u$ is $r\,\Pi u$.

The \emph{cross product} of six vectors $c_1,\dots,c_6\in\R^7$ is the vector
$\cross(c_1,\dots,c_6)\in\R^7$ defined by
\[
  \ip{\cross(c_1,\dots,c_6)}{x}=\det[\,c_1\ \cdots\ c_6\ x\,]\qquad\text{for all }x\in\R^7 .
\]
It is orthogonal to each $c_i$, and its components are the signed $6\times6$ minors of the matrix
$[\,c_1\ \cdots\ c_6\,]$.

\begin{definition}\label{def:X}
For $(\theta,\alpha)\in S^5\times[0,\pi]$ the linear map $X=X_{\theta,\alpha}\colon\R^7\to\R^7$ is
\[
  X(b)=\sum_{i=1}^{6}(-1)^{i-1}\,\theta_i\ \cross\bigl(\Pi_1,\dots,\widehat{\Pi_i},\dots,\Pi_6,\ b\bigr),
\]
where the hat means that the column $\Pi_i$ is left out, and
\[
  D=D(\theta,\alpha)=\tfrac12\sum_{k=1}^{7}\abs{X(\bu_k)}^2\ \ge 0 .
\]
\end{definition}

The entries of the matrix of $X$ are polynomials in $\theta$, $\cos\alpha$ and $\sin\alpha$; no choice of
basis enters.

\begin{lemma}\label{lem:X}
Let $(\theta,\alpha)\in S^5\times[0,\pi]$, let $t_1,\dots,t_5$ be a positive basis of $\theta^\perp$, and let
$L=[\,\Pi t_1\ \cdots\ \Pi t_5\,]$, a $7\times5$ matrix.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=3pt]
\item $X(b)=\cross(\Pi t_1,\dots,\Pi t_5,\ b)$ for all $b\in\R^7$.
\item $D=\det(L^{\mathsf T}L)$. So $D>0$ if and only if $\Pi$ is injective on $\theta^\perp$.
\item Suppose $D>0$. Let $\nu=\nu(\theta,\alpha)$ be the orthogonal complement of $\Pi(\theta^\perp)$ in
  $\R^7$, a plane, let $P_\nu$ be the orthogonal projection of $\R^7$ onto $\nu$, and let
  $J\colon\nu\to\nu$ be the rotation by a quarter turn for which $(\Pi t_1,\dots,\Pi t_5,e,Je)$ is a
  positively oriented basis of $\R^7$ for every nonzero $e\in\nu$. Then
  \[
    X=\sqrt{D}\ J\,P_\nu,\qquad\text{hence}\qquad P_\nu=-\frac{X^2}{D},\qquad J=\frac{X}{\sqrt D}\ \text{ on }\nu,
    \qquad \abs{X(b)}=\sqrt D\,\abs{P_\nu b}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\bu'_1,\dots,\bu'_6$ be the standard basis of $\R^6$. For $x\in\R^6$,
$\det[\,x\ t_1\ \cdots\ t_5\,]=\ip{x}{\theta}=\sum_i(-1)^{i-1}\theta_i\det[\,x\ \bu'_1\cdots\widehat{\bu'_i}\cdots\bu'_6\,]$.
Hence $t_1\wedge\dots\wedge t_5=\sum_i(-1)^{i-1}\theta_i\,\bu'_1\wedge\dots\widehat{\bu'_i}\dots\wedge\bu'_6$ as $5$-vectors. Now
apply $\Pi$ to each factor and use that $\cross(c_1,\dots,c_5,b)$ is multilinear and alternating in
$c_1,\dots,c_5$.

(c) Put $G=\det(L^{\mathsf T}L)>0$ and $n=\cross(\Pi t_1,\dots,\Pi t_5,b)$. Then $n$ is orthogonal to the
columns of $L$ and to $b$, so $n\in\nu$ and $n\perp P_\nu b$. Replacing $b$ by $P_\nu b$ changes neither $n$ nor
the determinant $\det[\,L\ b\ n\,]=\abs n^2$. Since $P_\nu b$ and $n$ are orthogonal to the columns of $L$ and to
each other, $\det[\,L\ P_\nu b\ n\,]=\pm\sqrt G\,\abs{P_\nu b}\,\abs n$. Hence $\abs n=\sqrt G\,\abs{P_\nu b}$, the sign is
$+$, and $n=\sqrt G\,JP_\nu b$. The other formulas follow from $J^2=-1$ on $\nu$, once $G=D$.

(b) If $L$ has rank $5$, then by (c) $\sum_k\abs{X(\bu_k)}^2=G\sum_k\abs{P_\nu\bu_k}^2=2G$, the trace of $P_\nu$ being
$2$. If not, both sides vanish.
\end{proof}

Since $dQ_{-\theta}=-dQ_\theta$, we have $\Pi(-\theta,\pi-\alpha)=-\Pi(\theta,\alpha)$. In Definition~\ref{def:X} the
sign of $\theta_i$ and the signs of five columns then change, so
\begin{equation}\label{eq:Xeven}
  X_{-\theta,\pi-\alpha}=X_{\theta,\alpha},\qquad D(-\theta,\pi-\alpha)=D(\theta,\alpha).
\end{equation}

\subsection{The normal plane and its frame}\label{sec:frame}

From here on $(\theta,\tau)\in S^5\times(-1,1)$, $\alpha=\alpha(\tau)$, and $\Pi$, $X$, $D$, $\nu$, $P_\nu$,
$J$ are taken at $(\theta,\alpha(\tau))$. By Lemma~\ref{lem:X}, when $D>0$ the plane $\nu$ is the normal plane
in $\R^7$, at the point $F(p)$, of the image under $F$ of the latitude sphere through $p$.

\smallskip\noindent\emph{The transverse derivative.} $b_0=b_0(\theta,\tau)\in\R^7$ is the derivative of $F$ in
$\tau$ at fixed $\theta$:
\begin{equation}\label{eq:b0}
  b_0=\alpha'(\tau)\bigl(-\sin\alpha\ p+\cos\alpha\ r\,Q(\theta)\bigr)+\cos\alpha\ \bigl(-\tfrac{\tau}{r}\,\theta,\ 1\bigr)
  -\sin\alpha\ \tfrac{\tau}{r}\,Q(\theta),
\end{equation}
with $\alpha'(\tau)=\frac{\pi}{1.6}\,\sigma'\bigl(\frac{\tau+0.8}{1.6}\bigr)$. Its normal part is
\[
  v=P_\nu b_0=-\frac{X(X(b_0))}{D}\in\nu,\qquad \abs{v}=\frac{\abs{X(b_0)}}{\sqrt D},\qquad
  \hat v=\frac{v}{\abs v}\ \text{ where } v\ne0 .
\]
\emph{The frame from $w$.} With the constant angle $\varphi=55.8^\circ$ and $w=w(\theta,\alpha(\tau))$,
\[
  e_0=\frac{1}{\abs{X(w)}}\Bigl(\sin\varphi\ X(w)-\cos\varphi\ \frac{X(X(w))}{\sqrt D}\Bigr)\in\nu
  \qquad\text{where } X(w)\ne0 .
\]
By Lemma~\ref{lem:X}, $e_0=\cos\varphi\ g+\sin\varphi\ Jg$ with $g=P_\nu w/\abs{P_\nu w}$: it is the unit vector
in the direction of the normal part of $w$, turned by $\varphi$.

\smallskip\noindent\emph{Two cut-offs.} $\chi,\lambda\colon[-1,1]\to[0,1]$ are
\[
  \chi(\tau)=\sigma\Bigl(\frac{\abs\tau-0.688}{0.08}\Bigr),\qquad
  \lambda(\tau)=1-\sigma\Bigl(\frac{\abs\tau-0.768}{0.112}\Bigr).
\]
\smallskip\noindent\emph{The frame and the amplitude.} The unit vectors $e_1,e_2\in\nu$ and the number
$\rho\ge0$ are
\[
  e_1=\frac{(1-\chi)\,e_0+\chi\,\hat v}{\abs{(1-\chi)\,e_0+\chi\,\hat v}},\qquad e_2=\frac{X(e_1)}{\sqrt D}=Je_1,
  \qquad \rho=2\lambda\sqrt{\abs{v}^2+0.66^2}.
\]
A term with a vanishing cut-off is read as zero. Table~\ref{tab:zones} lists the resulting ranges of
$\abs\tau$.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}llll@{}}\toprule
range of $\abs\tau$ & name & cut-offs & what happens\\\midrule
$[0,\ 0.688]$ & full zone & $\chi=0$, $\lambda=1$ & $e_1=e_0$, full amplitude\\
$[0.688,\ 0.768]$ & turning zone & $\lambda=1$ & $e_1$ turns from $e_0$ to $\hat v$\\
$[0.768,\ 0.88]$ & cut-off zone & $\chi=1$ & $e_1=\hat v$, amplitude goes to $0$\\
$[0.88,\ 1]$ & caps & $\lambda=0$ & no ripple; $F_1=F$\\\bottomrule
\end{tabular}
\caption{The zones.}\label{tab:zones}
\end{table}

\subsection{The ripple and the map \texorpdfstring{$F_1$}{F1}}

Define
\[
  \beta=2.404825557695773,\qquad \varepsilon_0=\int_0^1\cos(\beta\cos2\pi u)\,du\approx-1.2\times10^{-16}.
\]
Here $\beta$ is the first zero of the Bessel function of order zero, rounded to sixteen digits; the
integral is the value of that function at $\beta$, which is why $\varepsilon_0$ is small and not zero. The
functions $\Kc,\Ks\colon\R\to\R$ are
\[
  \Kc(\xi)=\int_0^{\xi}\bigl(\cos(\beta\cos2\pi u)-\varepsilon_0\bigr)\,du,\qquad
  \Ks(\xi)=\int_0^{\xi}\sin(\beta\cos2\pi u)\,du .
\]
The integrands are even and have mean zero over a period, so $\Kc$ and $\Ks$ are odd and periodic with
period $1$; they are real analytic.

\begin{definition}\label{def:F1}
Let $N>0$ be real. The map $F_1\colon S^6\to\R^7$ is
\[
  F_1(p)=F(p)+\frac{\rho}{N}\Bigl(\Kc(N\tau)\,e_1+\Ks(N\tau)\,e_2\Bigr)\qquad\text{for }p=(r\theta,\tau),\ \abs\tau<0.88,
\]
with $\rho,e_1,e_2$ evaluated at $(\theta,\tau)$, and $F_1(p)=F(p)$ for all other $p\in S^6$.
\end{definition}

The definition requires, for all $\theta\in S^5$:
\begin{enumerate}[label=\textup{(W\arabic*)},itemsep=1pt,topsep=3pt]
\item $D(\theta,\alpha)>0$ for all $\alpha\in[0,\pi]$;
\item $X(w)\ne0$ at $(\theta,\alpha(\tau))$ for $\abs\tau\le0.768$;
\item $v(\theta,\tau)\ne0$ for $0.688\le\abs\tau\le0.88$;
\item $(1-\chi)\,e_0+\chi\,\hat v\ne0$ at $(\theta,\tau)$ for $0.688\le\abs\tau\le0.768$.
\end{enumerate}
Theorem~\ref{thm:main} includes them.

\begin{proposition}\label{prop:even}
Assume \textup{(W1)--(W4)}. Then for every real $N>0$:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=3pt]
\item $F$ and $F_1$ are $C^\infty$ on $S^6$, including the poles: $F(p)=p$ for $\tau\le-0.8$, $F(p)=-p$ for
  $\tau\ge0.8$, and $F_1=F$ for $\abs\tau\ge0.88$.
\item $F(-p)=F(p)$ and $F_1(-p)=F_1(p)$ for all $p\in S^6$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) In the coordinates $(\theta,\tau)$ all ingredients are smooth where they are used, by (W1)--(W4).
Since $\sigma$ is flat at $0$ and $1$, the cut-offs $\chi$, $\lambda$ are smooth and the ripple term vanishes
to infinite order at $\abs\tau=0.88$. The two formulas for $F$ are \eqref{eq:F} with $\alpha=0$ and $\alpha=\pi$,
and they extend smoothly over the poles.

(b) At the poles, $F_1(\pm\bu_7)=F(\pm\bu_7)=-\bu_7$ by (a). Away from them the antipodal map is
$(\theta,\tau)\mapsto(-\theta,-\tau)$, under which $\alpha\mapsto\pi-\alpha$ and $p\mapsto-p$. So
$\cos\alpha\,p$ and $\sin\alpha\,r\,Q(\theta)$ are unchanged, and $F$ is even. Then $b_0$ changes sign, being the
$\tau$-derivative of an even map. By \eqref{eq:Xeven} and \eqref{eq:wodd}, $X$ and $D$ are unchanged and
$w$ changes sign. So $v$, $e_0$, $e_1$ and $e_2=X(e_1)/\sqrt D$ change sign, while $\rho$, $\chi$,
$\lambda$ are unchanged. Finally $\Kc$ and $\Ks$ are odd, so the ripple term is unchanged.
\end{proof}

\subsection{The statement}\label{sec:theorem}

\begin{theorem}[computer assisted]\label{thm:main}
The conditions \textup{(W1)--(W4)} hold, and for every real $N\ge512$ the map $F_1\colon S^6\to\R^7$ of
Definition~\textup{\ref{def:F1}} is a $C^\infty$ immersion with $F_1(-p)=F_1(p)$ for all $p\in S^6$. Hence
$F_1$ induces a $C^\infty$ immersion of $\RP^6=S^6/\{\pm1\}$ in $\R^7$.
\end{theorem}

\begin{remark}\label{rem:scope}
The bound $512$ comes from the estimates and not from the map: a numerical search finds no singular
point already at $N=140$ (Section~\ref{sec:evidence}).

No immersion of $\RP^6$ in $\R^7$ is injective: a closed hypersurface embedded in $\R^7$ separates it
and is therefore two-sided and orientable. In fact a self-transverse immersion of $\RP^6$ in $\R^7$ has an
odd number of septuple points \cite[Section~5]{Eccles}. It would be interesting to locate those of
$F_1$.
\end{remark}

\begin{table}[ht]\centering\small
\begin{tabular}{@{}lll@{}}\toprule
symbol & type & defined by\\\midrule
$(\theta,\tau)$ & $S^5\times(-1,1)$, coordinates on $S^6\setminus\{\pm\bu_7\}$ & $p=(r\theta,\tau)$, $r=\sqrt{1-\tau^2}$\\
$\sigma$ & $\R\to[0,1]$, $C^\infty$ & the step\\
$\alpha$ & $[-1,1]\to[0,\pi]$ & $\pi\sigma((\tau+0.8)/1.6)$\\
$Q$ & $\R^6\to\R^7$, quartic form & Table~\ref{tab:Q}\\
$F$ & $S^6\to\R^7$ & \eqref{eq:F}\\
$w$ & $\R^6\times\R\to\R^7$ & \eqref{eq:w}, Table~\ref{tab:w}\\
$\Pi$ & $S^5\times[0,\pi]\to\Hom(\R^6,\R^7)$ & $\cos\alpha\,\iota+\sin\alpha\,dQ_\theta$\\
$\cross$ & $(\R^7)^6\to\R^7$ & $\ip{\cross(c_1,\dots,c_6)}{x}=\det[\,c_1\cdots c_6\ x\,]$\\
$X$ & $S^5\times[0,\pi]\to\Hom(\R^7,\R^7)$ & Definition~\ref{def:X}\\
$D$ & $S^5\times[0,\pi]\to[0,\infty)$ & Definition~\ref{def:X}; Gram determinant of $\Pi$ on $\theta^\perp$\\
$\nu$, $P_\nu$, $J$ & plane in $\R^7$, projection, quarter turn & Lemma~\ref{lem:X}\\
$b_0$ & $S^5\times(-1,1)\to\R^7$ & $\partial F/\partial\tau$, \eqref{eq:b0}\\
$v$, $\hat v$ & $S^5\times(-1,1)\to\R^7$, values in $\nu$ & $v=P_\nu b_0$\\
$e_0$ & $S^5\times[-0.768,0.768]\to\R^7$, unit, in $\nu$ & normal part of $w$, turned by $\varphi=55.8^\circ$\\
$\chi$, $\lambda$ & $[-1,1]\to[0,1]$ & the cut-offs\\
$e_1$, $e_2$ & $S^5\times(-0.88,0.88)\to\R^7$, orthonormal, in $\nu$ & Section~\ref{sec:frame}\\
$\rho$ & $S^5\times(-1,1)\to[0,\infty)$ & $2\lambda\sqrt{\abs v^2+0.66^2}$\\
$\beta$, $\varepsilon_0$ & real constants & $2.404825557695773$, $\int_0^1\cos(\beta\cos2\pi u)\,du$\\
$\Kc$, $\Ks$ & $\R\to\R$, odd, period $1$ & the integrals above\\
$F_1$ & $S^6\to\R^7$, depends on $N>0$ & Definition~\ref{def:F1}\\\bottomrule
\end{tabular}
\caption{Notation. ``In $\nu$'' means: with values in the plane $\nu(\theta,\alpha(\tau))$.}\label{tab:notation}
\end{table}

\section{Why \texorpdfstring{$F_1$}{F1} is an immersion for large \texorpdfstring{$N$}{N}}\label{sec:proof}

By Proposition~\ref{prop:even}, $F_1(p)=\pm p$ for $\abs\tau\ge0.88$, which is an immersion. It remains to
treat $\abs\tau<0.88$, in the coordinates $(\theta,\tau)$.

\subsection{The differential}

Fix $(\theta,\tau)$ with $\abs\tau<0.88$ and a positive basis $t_1,\dots,t_5$ of $\theta^\perp$. The
differential of $F_1$ with respect to the directions $t_1,\dots,t_5$ in $\theta$ and to $\partial/\partial\tau$ is
a $7\times6$ matrix $dF_1$. For a map $g$ of $(\theta,\tau)$ with values in $\R^7$ write $\partial_\theta g$ for the
$7\times5$ matrix of its derivatives in the directions $t_j$. Let
\[
  A=[\,\Pi t_1\ \cdots\ \Pi t_5\,]\quad(7\times5),\qquad \xi=N\tau,\qquad a=\beta\cos(2\pi\xi)\in[-\beta,\beta].
\]
Since $\Kc'(\xi)=\cos a-\varepsilon_0$ and $\Ks'(\xi)=\sin a$, differentiating Definition~\ref{def:F1} gives
\begin{equation}\label{eq:split}
  dF_1=M_0+\frac1N\,R,\qquad M_0=[\,rA\ |\ m\,],\qquad m=b_0+\rho\bigl((\cos a-\varepsilon_0)\,e_1+\sin a\ e_2\bigr),
\end{equation}
\[
  R=\Kc(\xi)\,R^1+\Ks(\xi)\,R^2,\qquad R^i=\bigl[\,\partial_\theta(\rho e_i)\ \big|\ \partial_\tau(\rho e_i)\,\bigr]\quad(7\times6,\ i=1,2).
\]
The matrices $A$, $R^1$, $R^2$ and the vectors $b_0,e_1,e_2$ depend on $(\theta,\tau)$ only. The number $N$
enters through the factor $1/N$ and through the phase $\xi$, and the phase enters $M_0$ only through the
angle $a$. Writing $Rx=[\,R^1\ R^2\,]\binom{\Kc x}{\Ks x}$ for $x\in\R^6$ we get
\begin{equation}\label{eq:Rbound}
  \norm{R}\le\Kmax\,\norm{[\,R^1\ R^2\,]},\qquad \Kmax:=\sup_\xi\sqrt{\Kc(\xi)^2+\Ks(\xi)^2},
\end{equation}
where $[\,R^1\ R^2\,]$ is the $7\times12$ matrix with these blocks.

The vector $m$ shows what the ripple does. Without the ripple the last column of $M_0$ is $b_0$, and $F$
is singular exactly where the normal part $v=P_\nu b_0$ vanishes. With the ripple the normal part of the
last column is $v$ plus a vector of length about $\rho$. At full amplitude $\rho>\abs v$, so the sum
cannot vanish; where the amplitude is cut off, $v\ne0$ and the added vector makes an angle of at most
$\beta<\pi$ with $v$. The added vector has
mean zero over a period, by the definition of $\varepsilon_0$, so the ripple term in $F_1$ itself has
size $\rho/N$.

\subsection{A lower bound for the least singular value}

\begin{lemma}\label{lem:two}
Let $A$ be a real $7\times5$ matrix, $m\in\R^7$, $r>0$, and let $P$ be the orthogonal projection of
$\R^7$ onto the orthogonal complement of the column space of $A$. Suppose
\[
  \smin(A)\ge S>0,\qquad \abs{m-Pm}\le t,\qquad \abs{Pm}\ge n>0 .
\]
Then $\smin([\,rA\ |\ m\,])\ge s$, where $s=s(rS,t,n)$ is the smaller singular value of the matrix
$\bigl(\begin{smallmatrix} rS & t\\ 0 & n\end{smallmatrix}\bigr)$:
\[
  s=\sqrt{\tfrac12\Bigl(\Sigma-\sqrt{\Sigma^2-4r^2S^2n^2}\Bigr)},\qquad \Sigma=r^2S^2+t^2+n^2 .
\]
\end{lemma}

\begin{proof}
Since $A$ is injective, $m-Pm=rAy$ for a unique $y\in\R^5$, and $rS\abs y\le\abs{rAy}\le t$. Let
$(x,c)\in\R^5\times\R$ be a unit vector. Then
\[
  \abs{rAx+cm}^2=\abs{rA(x+cy)}^2+c^2\abs{Pm}^2\ \ge\ r^2S^2\abs{x+cy}^2+c^2n^2 .
\]
Put $\eta=\abs x$ and $\gamma=\abs c$, so $\eta^2+\gamma^2=1$, and let $T$ be the $2\times2$ matrix of the
statement. If $rS\eta\ge t\gamma$, then $rS\abs{x+cy}\ge rS\eta-t\gamma\ge0$ and the right-hand side is at
least $(rS\eta-t\gamma)^2+n^2\gamma^2=\abs{T(\eta,-\gamma)}^2\ge s^2$. If $rS\eta<t\gamma$, put
$\eta'=t\gamma/(rS)>\eta$; the right-hand side is at least
$n^2\gamma^2=\abs{T(\eta',-\gamma)}^2\ge s^2(\eta'^2+\gamma^2)\ge s^2$.
\end{proof}

We apply the lemma at each $(\theta,\tau)$ with $A$ as above, $P=P_\nu$ and $m$ from \eqref{eq:split}. Since
$e_1,e_2\in\nu$, the tangential part $m-P_\nu m=b_0-v$ does not depend on the phase, and
$P_\nu m=v+\rho((\cos a-\varepsilon_0)e_1+\sin a\ e_2)$. Two estimates give a bound $n$ valid for all
$a\in[-\beta,\beta]$.
\begin{itemize}[leftmargin=2em,itemsep=2pt,topsep=3pt]
\item \emph{Where $\lambda=1$} (that is, $\abs\tau\le0.768$): here $\rho=2\sqrt{\abs v^2+0.66^2}$ and
  \[\abs{P_\nu m}\ \ge\ \rho-\abs v-\abs{\varepsilon_0}\rho\ \ge\ \sqrt3\cdot0.66-\abs{\varepsilon_0}\rho,\]
  because $2\sqrt{x^2+c^2}-x\ge\sqrt3\,c$ for $x\ge0$ and $c>0$.
\item \emph{Where $e_1=\hat v$} (that is, $0.768\le\abs\tau\le0.88$): with $\mu=\rho/\abs v$,
  \[\abs{P_\nu m}\ \ge\ \abs v\sqrt{1+2\mu\cos a+\mu^2}-\abs{\varepsilon_0}\rho\ \ge\ \abs v\sqrt{1+2\mu\cos\beta+\mu^2}-\abs{\varepsilon_0}\rho,\]
  since $\cos a\ge\cos\beta$ for $\abs a\le\beta<\pi$; and $\sqrt{1+2\mu\cos\beta+\mu^2}\ge\sin\beta$ for all $\mu\ge0$.
\end{itemize}

\subsection{The four ingredients}\label{sec:ingredients}

\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt,topsep=3pt]
\item \emph{The latitude spheres are immersed}: $D>0$ on $S^5\times[0,\pi]$, which is \textup{(W1)}. In
  quantitative form, $\smin(A)\ge S^*$ on $S^5\times[0,\pi]$ with a constant $S^*>0$.
\item \emph{The normal planes have a nowhere-zero field}: $X(w)\ne0$, that is $P_\nu w\ne0$, on
  $S^5\times[0,\pi]$. This gives \textup{(W2)} and makes $e_0$ a smooth unit field with values in $\nu$,
  odd under $(\theta,\tau)\mapsto(-\theta,-\tau)$.
\item \emph{The differential splits} as in \eqref{eq:split}, and Lemma~\textup{\ref{lem:two}} with the two
  estimates above gives $\smin(M_0)\ge s>0$ at every point, for every phase.
\item \emph{A computation over boxes} shows that
  \begin{equation}\label{eq:boxtest}
    \Kmax\,\norm{[\,R^1\ R^2\,]}<N^*\,s\qquad\text{with }N^*=512
  \end{equation}
  at every $(\theta,\tau)$ with $\abs\tau\le0.88$, where $s=s(rS,t,n)$ is formed with bounds $S,t,n$ valid at
  that point; along the way it establishes \textup{(W3)} and \textup{(W4)}.
\end{enumerate}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}}, given \textup{(i)}, \textup{(ii)} and \textup{(iv)}]
By (i), (ii) and (iv) the conditions (W1)--(W4) hold, so $F_1$ is smooth and even
(Proposition~\ref{prop:even}). Let $N\ge512$ and $\abs\tau<0.88$. By \eqref{eq:split}, \eqref{eq:Rbound}, the
inequality $\smin(M+E)\ge\smin(M)-\norm{E}$ for singular values, Lemma~\ref{lem:two} and \eqref{eq:boxtest},
\[
  \smin(dF_1)\ \ge\ \smin(M_0)-\frac{\norm R}{N}\ \ge\ s-\frac{\Kmax\norm{[\,R^1\ R^2\,]}}{N}\ >\ s\Bigl(1-\frac{512}{N}\Bigr)\ \ge 0 .
\]
So $dF_1$ is injective there, and on the caps $F_1(p)=\pm p$.
\end{proof}

\section{The computer part}\label{sec:computer}

The certificates \textup{(C1)}--\textup{(C4)} are computations in rigorous arithmetic (\level{2}).
Each of \textup{(C1)}, \textup{(C2)} and \textup{(C4)} is produced by one program and checked by a
second, which shares no code with the first; \textup{(C3)} is a single computation of two constants.
Table~\ref{tab:certs} gives the sizes; no box failed in either program. The programs and logs are
with the data (Section~\ref{sec:method}).

\begin{table}[ht]\centering\small
\begin{tabular}{@{}llrr@{}}\toprule
certificate & domain & boxes & further halvings\\\midrule
\textup{(C1)}\quad $\smin(A)\ge0.20$ & $S^5\times[0,\pi]$ & $1{,}241{,}689{,}217$ & $70{,}644{,}351$\\
\textup{(C2)}\quad $\smin[\,A\ |\ w\,]\ge0.15$ & $S^5\times[0,\pi]$ & $1{,}332{,}249{,}546$ & $179{,}704{,}910$\\
\textup{(C4)}\quad box test, full zone & $\abs\tau\le0.688$ & $1{,}889{,}484{,}223$ & $989{,}636{,}102$\\
\textup{(C4)}\quad box test, turning zone & $0.688\le\abs\tau\le0.768$ & $33{,}633{,}569$ & $6{,}979{,}371$\\
\textup{(C4)}\quad box test, cut-off zone & $0.768\le\abs\tau\le0.88$ & $24{,}960{,}859$ & $3{,}778{,}508$\\\bottomrule
\end{tabular}
\caption{The certificates. The last column counts the halvings the second program made before it
accepted the boxes.}\label{tab:certs}
\end{table}

\paragraph{Boxes.} $S^5$ is covered by the radial projections of the faces of the cube $[-1,1]^6$. The six
faces $\{x_f=1\}$ give half of the sphere, and the other half follows from the symmetry
$(\theta,\alpha)\mapsto(-\theta,\pi-\alpha)$, respectively $(\theta,\tau)\mapsto(-\theta,-\tau)$. A box is a product of
intervals in the five free coordinates of a face and in $\alpha$ or $\tau$. A program tries to prove the
required inequality on a box and halves the box if it cannot. The certificate is the record of the
halvings, so the boxes of a certificate partition the domain by construction.

\paragraph{\textup{(C1)} and \textup{(C2)}: ingredients \textup{(i)} and \textup{(ii)}.} The statements are
\[
  \textup{(C1)}\quad \smin(A)\ge0.20,\qquad\qquad \textup{(C2)}\quad \smin[\,A\ |\ w\,]\ge0.15
  \qquad\text{for all }(\theta,\alpha)\in S^5\times[0,\pi],
\]
with $w$ not normalised; \textup{(C2)} implies $P_\nu w\ne0$. On a box the first program uses the
following: if $K$ is a $6\times7$ matrix and $\hat G$ a linear map onto $\theta^\perp\oplus\R$ with
$\norm{K[A\,|\,w]\hat G-I}\le q<1$, then $\smin[A\,|\,w]\ge(1-q)/(\norm K\norm{\hat G})$. It takes $K$ and $\hat G$
from a floating-point singular value decomposition at the centre of the box, expands
$K[A\,|\,w]\hat G-I$ to second order in interval arithmetic with outward rounding, and bounds the remainder
by majorant series that use rigorous bounds for the suprema of $\abs Q$ and $\abs w$. The second program
shares no code with the first. It represents $\theta$ and all derived quantities by Taylor models of
degree $3$ in the six box variables, in double precision with rounding errors charged explicitly
(not by directed rounding), uses another lift to the tangent space and no supremum constants, and may
halve a box up to eight more times. For \textup{(C2)} the table gives the certificate that the second
program checked in full; the first program, with its final bounds for the suprema, proves \textup{(C2)} on
a refinement of it with $1{,}388{,}871{,}448$ boxes.

\paragraph{\textup{(C3)}: constants.} The supremum $\Kmax$ is attained at $\xi=1/4$ and satisfies
\[
  0.1874354\le\Kmax\le0.1874380 ;
\]
the programs use $\Kmax\le0.187438$. This comes from $15$ terms of the Fourier series of $\Kc$ and $\Ks$,
whose coefficients are values of Bessel functions at $\beta$, with a bound for the rest, evaluated in ball arithmetic at $200{,}000$ points, together with the bound $1+\abs{\varepsilon_0}$ for
the length of $(\Kc',\Ks')$. Further, $\varepsilon_0=-1.2012\times10^{-16}$, with an error below $10^{-37}$.

\paragraph{\textup{(C4)}: ingredient \textup{(iv)}.} The domain $\abs\tau\le0.88$ is divided into the first three
zones of Table~\ref{tab:zones}, and in each zone the formulas of that zone are used. On a box the program
computes an upper bound $R_{\mathrm{box}}$ for $\Kmax\norm{[\,R^1\ R^2\,]}$ and a lower bound $s_{\mathrm{box}}$ for
$s$; the box passes if $R_{\mathrm{box}}<512\,s_{\mathrm{box}}$. For $s$ it uses Lemma~\ref{lem:two} with: $S$ from
a preconditioned inverse of $A$ at the centre of the box, or from \textup{(C1)}; the smaller of
$\sqrt{\abs{b_0}^2-\abs v^2}$ and $S\abs{A^+b_0}$ for $t$, with $A^+$ the pseudo-inverse (the proof of
Lemma~\ref{lem:two} uses only $rS\abs y\le t$); and $n$ from the two estimates of Section~\ref{sec:proof}. For
$R$ it uses that, in the frame $(e_1,e_2)$, the normal part of $[\,\partial(\rho e_1)\ |\ \partial(\rho e_2)\,]$ has norm
exactly $\sqrt{\abs{\partial\rho}^2+\rho^2\abs\omega^2}$, with $\omega$ the turning rate of $e_1$ in $\nu$, and it bounds the
tangential part through $A^+$ and the second derivatives of $Q$. The arithmetic is Taylor models of
degree $3$ in six variables in double precision, with one error bound each and rounding charged at a
fixed multiple of the sums of absolute values. Both programs use \textup{(C1)}. The first program also
uses \textup{(C2)} in the full zone. The second does not. After two guards were added to the first program in review, it was run again on
every box of its certificates, and every box passes. A certificate of \textup{(C4)} is not reproducible byte for byte: which side of a
box is halved can depend on the other boxes tested in the same batch of eight, though whether a box
passes does not. A box on which a
division or a square root cannot be bounded does not pass. So a passing box carries
positive lower bounds for $\abs v$ (turning and cut-off zones), for $\abs{P_\nu w}$ (full and turning zones)
and for $\abs{(1-\chi)e_0+\chi\hat v}$ (turning zone), and this is how \textup{(W2)--(W4)} are obtained.

\section{Numerical experiments}\label{sec:evidence}

Independently of the proof, we looked for singular points of $dF_1$ in floating point (\level{0}). For
each of $N=140$, $280$, $560$, $1{,}120$ a search with $10^6$ random points and $21{,}000$ descents found
none. The smallest singular values found, in the round metric of $S^6$, were
$0.0201$, $0.0493$, $0.0576$ and $0.0616$; the same search applied to $F$ finds its singular points. Two
implementations of $F_1$ that share no code agree at four test points to $3\times10^{-14}$, and the
formulas of Section~\ref{sec:map}, evaluated from the printed tables by the script \texttt{check\_map.py},
agree with them to $1.2\times10^{-14}$. The largest value found of the quotient
$\Kmax\norm{[\,R^1\ R^2\,]}/s$ of \eqref{eq:boxtest} is $303$, in the full zone; this is why $N^*=512$. The
smallest values found of $\smin(A)$ and $\smin[A\,|\,w]$ are $0.2472$ and $0.2030$, against the thresholds
$0.20$ and $0.15$ of \textup{(C1)} and \textup{(C2)}.

\section{Comments}\label{sec:found}\label{sec:symmetry}

\paragraph{How $Q$ and $w$ were found.} Condition \textup{(W1)} is a condition on the pencil
$\cos\alpha\,\iota+\sin\alpha\,dQ_\theta$; at $\alpha=\pi/2$ it says that $Q$ restricted to $S^5$ immerses $\RP^5$ in
$\R^7$. The quartic of Table~\ref{tab:Q} comes from a numerical descent on all $882$ coefficients, and the
field of Table~\ref{tab:w} was fitted in the linear family \eqref{eq:w}; the two were then moved together
and rounded to two decimals. The zones, the constant $0.66$ and the angle $\varphi$ were fixed by
measuring the quantities in \eqref{eq:boxtest}. A first version used a quintic step, which gives a
$C^1$ map; the step $\sigma$ makes it $C^\infty$.

\begin{remark}\label{rem:quadratic}
No quadratic form $Q\colon\R^6\to\R^7$ satisfies \textup{(W1)}. Write $Q(y)=B(y,y)$ with $B$ symmetric
bilinear. For unit vectors $a\ne\pm b$ put $x=(a+b)/2$ and $u=(a-b)/2$; then $u\perp x$, both are nonzero, and
$Q(a)-Q(b)=2\,dQ_x(u)$. So if $Q|_{S^5}$ is an immersion it is injective on $\RP^5$, hence an embedding of
$\RP^5$ in $\R^7$. There is none: $\bar w_2(\RP^5)$ is the term of degree $2$ of $(1+a)^{-6}=(1+a)^2$, which is
$a^2\ne0$, while an embedding in $\R^{5+2}$ forces $\bar w_2=0$ \cite[Section~4 and Corollary~11.4]{MS}.
\end{remark}

\paragraph{Symmetry.} The map $F_1$ has no symmetry beyond $F_1(-p)=F_1(p)$. The work began as a search
for an immersion with more, in the way Boy's surface has a threefold axis. Two observations limit
what is possible.

\begin{remark}\label{prop:invol}
Let $F\colon\RP^6\to\R^7$ be an immersion, $g\in SO(7)$ of order two, and $h$ a linear isometry of $\R^7$.
Then $F\circ g\ne h\circ F$. Indeed, if $F\circ g=h\circ F$ then $h^2=1$, because the image of $F$ lies in no hyperplane. The
fixed set of $g$ in $\RP^6$ has two components, of dimensions $6-d$ and $d-1$, where $d\in\{2,4,6\}$ is the
dimension of the $(-1)$-eigenspace of $g$. At a point of a component $C$ of dimension $c$, the injective
map $dF$ carries the $(\pm1)$-eigenspaces of $dg$ into those of $h$, so $c\le f\le c+1$ with
$f=\dim\ker(h-1)$; and $f\ne c$ if $c\ge1$, since $F$ immerses the closed manifold $C$ in $\ker(h-1)$. The two
components then give two different values of $f$. Consequently a compact group of such symmetries
is finite of odd order; in particular there is no immersion with the symmetry of $G_2$, of $SU(3)$ or
of a circle.
\end{remark}

\begin{remark}\label{prop:circle}
The quartic $Q$ alone cannot have a circle of symmetries of the following kind. Identify
$\R^6=\C^3$ and $\R^7=\C^3\times\R$, and suppose $Q=(Q_\C,Q_\R)$ satisfies
$Q(e^{i\psi}\theta)=(e^{im\psi}Q_\C(\theta),Q_\R(\theta))$ for an integer $m$. Then $dQ_\theta(i\theta)=(im\,Q_\C(\theta),0)$, and
\textup{(W1)} at the tangent vector $i\theta$ says that $Q_\C(\theta)$ is never a real multiple of $\theta$ (for
$m=0$ it fails outright). So $f=Q_\C/\abs{Q_\C}\colon S^5\to S^5$ never sends $\theta$ to $-\theta$ and has degree $1$.
But $f(e^{i\psi}\theta)=e^{im\psi}f(\theta)$, and such a map has degree $m^3$: all such maps are equivariantly
homotopic, since the quotient $\CP^2$ of the free action on the source has dimension $4<5$, and
$\theta\mapsto(\theta_1^m,\theta_2^m,\theta_3^m)/\abs{\cdot}$ (with conjugates for $m<0$) has degree $m^3$. Hence $m=1$, while the
monomials of a quartic have even weights. The argument leaves room for circle actions with unequal weights on the
target, and for finite groups of symmetries of $Q$.
\end{remark}

\paragraph{Earlier attempts.}\label{sec:pencilroutes} The construction above came after several others,
which we record briefly.
\begin{itemize}[leftmargin=2em,itemsep=1pt,topsep=3pt]
\item Even quartic maps $S^6\to\R^7$ with the symmetry of $\Z/7$ or of the group of order $21$ inside
  $G_2$, in the spirit of Ap\'ery's quartic model of Boy's surface \cite{Apery}. Numerical descent thinned
  the singular set but did not remove it.
\item A simplexwise linear immersion of the $49$-vertex triangulation of $\RP^6$ of Guyer, Steinerberger
  and Yang \cite[Section~1.2]{GSY}; see Remark~\ref{rem:floor} for vertex bounds.
\item Corrugating the formal immersion $(x,u)\mapsto x\times u$ given by the octonionic cross product.
\item Three successive ripples for a symmetric quartic with a singular set; the three directions
  exist numerically, but we found no formula for them.
\item A blend of two charts, which on $\RP^6$ had points where the rank of the differential is $4$.
\item Two structured forms of the pencil: on two copies of the imaginary quaternions, which a
  parity argument excludes, and on $\C\oplus\mathbb H$, which came close.
\end{itemize}
\begin{remark}[Vertex bounds]\label{rem:floor}
Let $f$ be a simplexwise linear immersion of a triangulated closed manifold. Scaling towards a vertex
shows that $f$ is injective on each closed vertex star. So if a point has $k$ preimages, the facets
containing them are pairwise vertex-disjoint. For $\RP^2$ in $\R^3$ there is a triple point, by Banchoff's
theorem \cite{Banchoff}, which covers polyhedral surfaces; this gives $3^2=9$ vertices, the number in
Brehm's polyhedral models of Boy's surface \cite{Brehm}.

\emph{Without symmetry.} A self-transverse smooth immersion of $\RP^6$ in $\R^7$ has a septuple point
\cite[Section~5]{Eccles}. Suppose the same holds for simplexwise linear immersions, as a smoothing
argument should show. Then such an immersion needs seven pairwise disjoint $6$-simplices, hence at
least $7^2=49$ vertices; the $49$-vertex triangulation of \cite{GSY} would be vertex-minimal for this
purpose, and the $45$-vertex triangulation of the same paper would carry no such immersion.

\emph{With the symmetry of the group of order $21$.} Here the bound is $57$, and it does not use the
hypothesis above. Let the group act on the triangulation as it does on the lines of $\R^7$, and let $f$
be equivariant. An element of order three fixes a $3$-plane in $\R^7$ and a projective plane in $\RP^6$.
Suppose the vertices it fixes span a triangulation of that plane. Then $f$ restricts to a simplexwise
linear immersion of $\RP^2$ in the $3$-plane, so at least nine vertices are fixed. Two of the seven
subgroups of order three generate the whole group, which fixes one point of $\RP^6$, so they share at
most one fixed vertex. Hence there are at least $7\cdot 8+1=57$ vertices.
\end{remark}

One question from this stage may be of independent interest: does every commutative bilinear
product on $\R^7$ have a nonzero element whose multiplication has rank at most $5$? A numerical search in the
full $196$-parameter family found no counterexample.

\section{A remark on eversions}\label{sec:eversion}

\begin{remark}\label{rem:eversion}
The construction is close to a natural one for an eversion of $S^6$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=2pt,topsep=3pt]
\item $F_1$ is an immersion of $S^6$ with $F_1=F_1\circ A$, where $A$ is the antipodal map, which reverses
  the orientation of $S^6$. So $F_1$ is a halfway model: if $H_s$, $s\in[0,1]$, is a regular homotopy from
  the inclusion $S^6\subset\R^7$ to $F_1$, then $H_s$ followed by $H_{1-s}\circ A$ is an eversion. Such an $H_s$
  exists by Smale's classification \cite[Theorem~A]{Smale}, because $\pi_6(SO(7))=0$: the fibration
  $SO(7)\to SO(8)\to S^7$ has a section, so $\pi_6(SO(7))$ injects into $\pi_6(SO(8))$, which is the stable group
  $\pi_6(SO)=0$ \cite{Bott}.
\item The base map $F$ already has the shape of such a homotopy, read along the height. By \eqref{eq:F},
  $F(p)=r\,(\cos\alpha\ \iota+\sin\alpha\ Q)(\theta)+\tau\cos\alpha\ \bu_7$: it carries the latitude spheres from $\iota$ to
  $-\iota$ through the even quartic $Q$. Among maps of the form ``immersed latitude spheres, then one
  ripple in the height direction'', the height profile is free, the caps may be turned by rotations of
  $\R^6$ at no cost (this only reparametrises a round cap), and the ripple can be switched on and off
  where the base map is an immersion. What a regular homotopy from the round sphere to $F_1$ within
  this class then requires is a two-parameter family of immersions of $S^5$ in $\R^7$ that joins the arc
  $\cos\alpha\ \iota+\sin\alpha\ Q$, $\alpha\in[0,\pi]$, to an arc of rotated inclusions $\iota\circ\exp(\phi I)$,
  $\phi\in[0,\pi]$, where $I$ is a complex structure on $\R^6$, with the end points $\iota$ and $-\iota$ fixed.
\item Such a family exists by the h-principle for immersions, that is, by the theory of Smale and
  Hirsch \cite{Smale,Hirsch} in its parametric form. The obvious candidate is
  $\cos\alpha\,\iota+\sin\alpha\,(\sin u\,Q+\cos u\,\iota\circ I)$ for $\alpha\in[0,\pi]$ and $u\in[0,\pi/2]$, with
  $I\theta=(-\theta_2,\theta_1,-\theta_4,\theta_3,-\theta_6,\theta_5)$. For the quartic $Q$ of this report it has
  singular points. One polynomial map repairs it: for the map $E\colon\R^6\to\R^7$ of degree four in
  Table~\ref{tab:E}, the family
  \[
    g_{\alpha,u}=\cos\alpha\,\iota+\sin\alpha\,\bigl(\sin u\,Q+\cos u\,\iota\circ I\bigr)+\sin\alpha\,\sin2u\,E
  \]
  shows no singular point on $S^5$ in floating point (\level{0}): over $10^6$ random points and $60{,}000$
  descents the smallest singular value met is $0.235$, against $0.247$ on the $Q$-arc itself (Section~\ref{sec:evidence}). A certificate for this family and the ripple along it are
  what remains for an explicit eversion of $S^6$.
\end{enumerate}
\end{remark}

\section{Methodology: use of AI tools}\label{sec:method}

The map was found by numerical search, and the proof was planned, programmed and cross-checked, with
Claude (Anthropic), in two sessions: one conversational session (Claude Fable~5.2) for
the mathematics (the reduction to the pencil condition, the specification of the ripple,
Lemmas~\ref{lem:X} and~\ref{lem:two}, the derivation and the review of the box tests), and one Claude Code
session (Claude Opus~5.5 and Claude Opus~5.6) for the numerical searches and for the programs in rigorous arithmetic, which it wrote and
ran. The searches
of Section~\ref{sec:symmetry} were carried out in the same way. The text of this report was drafted with the
same tools, including the generation of the tables from the data files and the numerical check of the
printed formulas against them; the references were located, and their bibliographic data and the
cited statements checked, by web search with them. The author directed the work and is responsible for
all statements.

\paragraph{Data and code.} {\sloppy The coefficient files, the parameter file and the scripts are in the
folder \texttt{reports/TR-2026-4} of \emph{personal communication},
\url{https://github.com/wkusner/personal-communication}, archived at
\href{https://doi.org/10.5281/zenodo.24173109}{doi:10.5281/zenodo.24173109}. The programs of
Section~\ref{sec:computer} are in the file \texttt{computations.zip} there, with the list of
certificate files; the certificates themselves are archived at
\href{https://doi.org/10.5281/zenodo.25844601}{doi:10.5281/zenodo.25844601}. The script \texttt{check\_map.py} evaluates the formulas
of Section~\ref{sec:map} from the generated tables and compares the result with the files and with the
stored test values.\par}

\appendix
\section{The coefficients}\label{sec:tables}

The tables are generated by the script \texttt{make\_tables.py} from three coefficient files, with the
components reordered as in Remark~\ref{rem:files}. The files and their SHA-256 hashes are
\begin{center}\footnotesize
\texttt{pair3-Q-2026-12-30.csv}\quad\texttt{\Qsha},\\
\texttt{pair3-w-2026-12-30.csv}\quad\texttt{\Wsha},\\
\texttt{leg-E-tenths-2026-12-31.csv}\quad\texttt{\Esha}.
\end{center}
A row labelled $a=a_1a_2a_3a_4a_5a_6$ is the integer vector $Q_a$ or $w^{(j)}_a$ that multiplies
$y^a=y_1^{a_1}\cdots y_6^{a_6}$; the files hold these vectors divided by $100$ (by $10$ for $E$), as
decimals. Checksums printed by
the script:
Table~\ref{tab:Q} has \Qrows\ rows, and the sum of the absolute values of its entries is \Qabssum, by column
\Qcolsums. Table~\ref{tab:w} has \Wrows\ rows, and the sum is \Wabssum, by column \Wcolsums. Table~\ref{tab:E} has
\Erows\ rows, and the sum is \Eabssum, by column \Ecolsums.

Table~\ref{tab:certfiles} lists the $43$ certificate files of Section~\ref{sec:computer} with their sizes
and SHA-256 hashes: $11.8$~GB in all, $1.6$~GB compressed.

\begin{table}[p]\centering\scriptsize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.88}
\begin{minipage}[t]{0.49\textwidth}\centering
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $Q_{1}$ & $Q_{2}$ & $Q_{3}$ & $Q_{4}$ & $Q_{5}$ & $Q_{6}$ & $Q_{7}$ \\
\midrule
000004 & $-90$ & $-25$ & $-14$ & $-7$ & $-76$ & $10$ & $-67$ \\
000013 & $-89$ & $11$ & $45$ & $51$ & $9$ & $146$ & $-8$ \\
000022 & $-71$ & $-51$ & $-39$ & $31$ & $57$ & $49$ & $-172$ \\
000031 & $-175$ & $4$ & $-24$ & $23$ & $56$ & $98$ & $-19$ \\
000040 & $12$ & $-15$ & $-57$ & $-11$ & $149$ & $-41$ & $-87$ \\
000103 & $40$ & $-31$ & $112$ & $-4$ & $-7$ & $24$ & $124$ \\
000112 & $-100$ & $8$ & $-89$ & $96$ & $-11$ & $-1$ & $134$ \\
000121 & $10$ & $91$ & $105$ & $-30$ & $-20$ & $36$ & $79$ \\
000130 & $-67$ & $101$ & $-105$ & $107$ & $18$ & $-21$ & $155$ \\
000202 & $11$ & $46$ & $-67$ & $-67$ & $-151$ & $40$ & $-100$ \\
000211 & $-29$ & $-44$ & $-82$ & $-44$ & $-45$ & $140$ & $-33$ \\
000220 & $115$ & $-41$ & $-81$ & $28$ & $18$ & $-38$ & $-31$ \\
000301 & $21$ & $64$ & $83$ & $-66$ & $-5$ & $23$ & $109$ \\
000310 & $-24$ & $89$ & $-79$ & $45$ & $-17$ & $41$ & $38$ \\
000400 & $90$ & $-6$ & $-26$ & $-19$ & $-40$ & $11$ & $4$ \\
001003 & $-31$ & $161$ & $-48$ & $-125$ & $-33$ & $-4$ & $-35$ \\
001012 & $61$ & $24$ & $127$ & $60$ & $-140$ & $-9$ & $-240$ \\
001021 & $15$ & $17$ & $40$ & $-113$ & $-90$ & $57$ & $-89$ \\
001030 & $51$ & $57$ & $200$ & $139$ & $42$ & $12$ & $-169$ \\
001102 & $-24$ & $-24$ & $46$ & $13$ & $2$ & $-10$ & $-33$ \\
001111 & $57$ & $84$ & $-21$ & $21$ & $-56$ & $2$ & $66$ \\
001120 & $-160$ & $102$ & $-11$ & $-6$ & $-102$ & $115$ & $-20$ \\
001201 & $74$ & $77$ & $-134$ & $-41$ & $11$ & $-4$ & $-68$ \\
001210 & $150$ & $16$ & $2$ & $104$ & $36$ & $-28$ & $-257$ \\
001300 & $-46$ & $41$ & $3$ & $54$ & $53$ & $30$ & $64$ \\
002002 & $35$ & $0$ & $22$ & $-44$ & $-60$ & $96$ & $-128$ \\
002011 & $-103$ & $-134$ & $-63$ & $40$ & $58$ & $145$ & $-14$ \\
002020 & $-13$ & $-20$ & $53$ & $-4$ & $65$ & $-58$ & $-88$ \\
002101 & $35$ & $-26$ & $94$ & $-12$ & $-24$ & $-40$ & $176$ \\
002110 & $-10$ & $58$ & $47$ & $-12$ & $-27$ & $70$ & $84$ \\
002200 & $170$ & $31$ & $58$ & $-39$ & $-41$ & $52$ & $-88$ \\
003001 & $-64$ & $133$ & $-4$ & $-71$ & $42$ & $-30$ & $-6$ \\
003010 & $5$ & $66$ & $116$ & $30$ & $-76$ & $1$ & $-246$ \\
003100 & $-52$ & $-15$ & $22$ & $27$ & $66$ & $42$ & $93$ \\
004000 & $68$ & $39$ & $39$ & $-35$ & $13$ & $43$ & $-101$ \\
010003 & $16$ & $31$ & $-9$ & $174$ & $2$ & $34$ & $75$ \\
010012 & $30$ & $-10$ & $-114$ & $37$ & $38$ & $29$ & $-100$ \\
010021 & $48$ & $27$ & $120$ & $238$ & $88$ & $-135$ & $184$ \\
010030 & $98$ & $5$ & $-213$ & $113$ & $6$ & $38$ & $-2$ \\
010102 & $38$ & $82$ & $72$ & $-49$ & $-113$ & $-191$ & $-113$ \\
010111 & $58$ & $-16$ & $70$ & $-87$ & $-13$ & $-47$ & $131$ \\
010120 & $85$ & $-18$ & $120$ & $-24$ & $-285$ & $-212$ & $12$ \\
010201 & $131$ & $11$ & $-103$ & $249$ & $-11$ & $-54$ & $154$ \\
010210 & $108$ & $77$ & $-87$ & $-59$ & $-2$ & $-59$ & $-58$ \\
010300 & $42$ & $-70$ & $3$ & $54$ & $-90$ & $-231$ & $-76$ \\
011002 & $43$ & $-134$ & $-117$ & $-1$ & $110$ & $21$ & $-47$ \\
011011 & $-226$ & $101$ & $-87$ & $-43$ & $-31$ & $-63$ & $66$ \\
011020 & $64$ & $118$ & $86$ & $-56$ & $-6$ & $143$ & $-46$ \\
011101 & $80$ & $-13$ & $58$ & $6$ & $-8$ & $-119$ & $111$ \\
011110 & $-121$ & $111$ & $100$ & $-140$ & $-11$ & $-80$ & $-132$ \\
011200 & $17$ & $-24$ & $70$ & $-65$ & $203$ & $57$ & $-122$ \\
012001 & $-87$ & $-22$ & $-55$ & $267$ & $39$ & $9$ & $-13$ \\
012010 & $-66$ & $-82$ & $-332$ & $-21$ & $11$ & $19$ & $65$ \\
012100 & $-231$ & $-87$ & $67$ & $-35$ & $-329$ & $-177$ & $-98$ \\
013000 & $-78$ & $-30$ & $-36$ & $-37$ & $147$ & $39$ & $-138$ \\
020002 & $-261$ & $-28$ & $103$ & $25$ & $-41$ & $-39$ & $49$ \\
020011 & $94$ & $65$ & $112$ & $89$ & $-37$ & $197$ & $229$ \\
020020 & $-238$ & $52$ & $2$ & $39$ & $35$ & $-3$ & $-112$ \\
020101 & $166$ & $13$ & $113$ & $-64$ & $-55$ & $-44$ & $320$ \\
020110 & $-154$ & $152$ & $-172$ & $92$ & $66$ & $26$ & $-155$ \\
020200 & $22$ & $118$ & $5$ & $7$ & $-6$ & $-45$ & $88$ \\
021001 & $-55$ & $220$ & $33$ & $-196$ & $-35$ & $-23$ & $36$ \\
021010 & $-7$ & $74$ & $58$ & $48$ & $-115$ & $58$ & $-329$ \\
\bottomrule
\end{tabular}\end{minipage}\hfill
\begin{minipage}[t]{0.49\textwidth}\centering
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $Q_{1}$ & $Q_{2}$ & $Q_{3}$ & $Q_{4}$ & $Q_{5}$ & $Q_{6}$ & $Q_{7}$ \\
\midrule
021100 & $65$ & $121$ & $1$ & $18$ & $-29$ & $57$ & $7$ \\
022000 & $80$ & $-12$ & $86$ & $104$ & $-49$ & $24$ & $-101$ \\
030001 & $40$ & $-18$ & $-18$ & $148$ & $-102$ & $-32$ & $-9$ \\
030010 & $54$ & $65$ & $-119$ & $-55$ & $-47$ & $-10$ & $-7$ \\
030100 & $-22$ & $-75$ & $35$ & $-55$ & $-58$ & $-248$ & $-133$ \\
031000 & $-19$ & $-97$ & $-9$ & $-45$ & $192$ & $-55$ & $-18$ \\
040000 & $-126$ & $-11$ & $-19$ & $71$ & $-84$ & $39$ & $56$ \\
100003 & $68$ & $-68$ & $9$ & $28$ & $-158$ & $70$ & $32$ \\
100012 & $90$ & $-71$ & $51$ & $24$ & $20$ & $278$ & $-2$ \\
100021 & $100$ & $-277$ & $-35$ & $265$ & $-12$ & $41$ & $-39$ \\
100030 & $33$ & $-170$ & $-56$ & $-3$ & $53$ & $86$ & $59$ \\
100102 & $127$ & $-66$ & $-185$ & $-3$ & $111$ & $-111$ & $6$ \\
100111 & $-70$ & $-2$ & $-10$ & $89$ & $52$ & $-3$ & $-93$ \\
100120 & $-86$ & $-264$ & $-256$ & $-45$ & $13$ & $-95$ & $12$ \\
100201 & $37$ & $-68$ & $-184$ & $21$ & $-206$ & $32$ & $-40$ \\
100210 & $-6$ & $27$ & $-92$ & $-98$ & $-5$ & $144$ & $64$ \\
100300 & $9$ & $-76$ & $-173$ & $-98$ & $50$ & $-46$ & $-22$ \\
101002 & $-28$ & $74$ & $-63$ & $34$ & $93$ & $52$ & $-49$ \\
101011 & $19$ & $103$ & $67$ & $13$ & $-59$ & $-37$ & $-96$ \\
101020 & $133$ & $49$ & $95$ & $104$ & $45$ & $-89$ & $55$ \\
101101 & $-88$ & $-54$ & $-68$ & $-85$ & $7$ & $184$ & $-54$ \\
101110 & $-196$ & $-19$ & $-133$ & $-99$ & $-32$ & $13$ & $-31$ \\
101200 & $-29$ & $184$ & $2$ & $188$ & $66$ & $18$ & $-107$ \\
102001 & $44$ & $-126$ & $-126$ & $82$ & $-195$ & $58$ & $-90$ \\
102010 & $126$ & $-93$ & $-188$ & $73$ & $109$ & $164$ & $1$ \\
102100 & $-98$ & $-46$ & $-192$ & $-154$ & $-31$ & $-16$ & $-32$ \\
103000 & $-7$ & $147$ & $58$ & $162$ & $37$ & $-9$ & $27$ \\
110002 & $-25$ & $180$ & $-109$ & $6$ & $24$ & $26$ & $93$ \\
110011 & $-21$ & $-54$ & $147$ & $-6$ & $105$ & $-2$ & $21$ \\
110020 & $112$ & $147$ & $-59$ & $72$ & $82$ & $-59$ & $189$ \\
110101 & $-21$ & $-212$ & $-49$ & $-77$ & $-31$ & $-3$ & $130$ \\
110110 & $-43$ & $121$ & $24$ & $28$ & $-39$ & $140$ & $-84$ \\
110200 & $-74$ & $61$ & $-89$ & $106$ & $-12$ & $-91$ & $65$ \\
111001 & $-26$ & $-73$ & $1$ & $39$ & $131$ & $-61$ & $-42$ \\
111010 & $70$ & $181$ & $305$ & $-62$ & $-190$ & $-68$ & $37$ \\
111100 & $92$ & $-43$ & $-44$ & $116$ & $109$ & $22$ & $-58$ \\
112000 & $98$ & $123$ & $-29$ & $-94$ & $-91$ & $87$ & $115$ \\
120001 & $-20$ & $-37$ & $14$ & $-72$ & $-221$ & $109$ & $77$ \\
120010 & $-19$ & $-135$ & $-176$ & $41$ & $95$ & $140$ & $-11$ \\
120100 & $17$ & $-15$ & $-281$ & $-102$ & $55$ & $-98$ & $84$ \\
121000 & $34$ & $39$ & $-140$ & $150$ & $125$ & $92$ & $-140$ \\
130000 & $-56$ & $147$ & $55$ & $-65$ & $-4$ & $-8$ & $138$ \\
200002 & $-106$ & $54$ & $35$ & $-50$ & $-69$ & $8$ & $48$ \\
200011 & $7$ & $117$ & $74$ & $127$ & $-69$ & $191$ & $155$ \\
200020 & $37$ & $-27$ & $1$ & $1$ & $193$ & $-29$ & $-18$ \\
200101 & $-12$ & $74$ & $120$ & $-71$ & $13$ & $-48$ & $223$ \\
200110 & $73$ & $123$ & $-142$ & $64$ & $31$ & $-31$ & $128$ \\
200200 & $134$ & $75$ & $-68$ & $-36$ & $-19$ & $-40$ & $126$ \\
201001 & $-31$ & $234$ & $-88$ & $-61$ & $16$ & $-4$ & $-105$ \\
201010 & $81$ & $-17$ & $93$ & $136$ & $-114$ & $-159$ & $-190$ \\
201100 & $34$ & $35$ & $-13$ & $103$ & $41$ & $68$ & $-22$ \\
202000 & $176$ & $-15$ & $40$ & $-111$ & $30$ & $0$ & $-56$ \\
210001 & $74$ & $100$ & $107$ & $31$ & $-73$ & $-6$ & $29$ \\
210010 & $25$ & $82$ & $-217$ & $-116$ & $-48$ & $101$ & $24$ \\
210100 & $-154$ & $-8$ & $-58$ & $-22$ & $82$ & $-195$ & $-202$ \\
211000 & $-16$ & $-164$ & $-29$ & $206$ & $238$ & $-64$ & $-113$ \\
220000 & $-102$ & $-17$ & $7$ & $102$ & $33$ & $-34$ & $134$ \\
300001 & $71$ & $-11$ & $36$ & $19$ & $-214$ & $36$ & $48$ \\
300010 & $76$ & $-81$ & $-26$ & $58$ & $110$ & $197$ & $37$ \\
300100 & $4$ & $23$ & $-194$ & $-43$ & $-5$ & $-2$ & $71$ \\
301000 & $-28$ & $38$ & $-66$ & $170$ & $7$ & $37$ & $-29$ \\
310000 & $22$ & $135$ & $-17$ & $-31$ & $0$ & $-5$ & $143$ \\
400000 & $49$ & $-36$ & $26$ & $5$ & $40$ & $-57$ & $78$ \\
\bottomrule
\end{tabular}\end{minipage}
\caption{\small The quartic $Q(y)=\frac{1}{100}\sum_{\abs a=4}Q_a\,y^a$: the integer rows $Q_a=(Q_1,\dots,Q_7)\in\Z^7$.}\label{tab:Q}
\end{table}

\begin{table}[p]\centering\scriptsize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.88}
\begin{minipage}[t]{0.49\textwidth}\centering
{\small factor $1$: the cubic form $w^{(0)}$}\\[3pt]
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $w^{(0)}_{1}$ & $w^{(0)}_{2}$ & $w^{(0)}_{3}$ & $w^{(0)}_{4}$ & $w^{(0)}_{5}$ & $w^{(0)}_{6}$ & $w^{(0)}_{7}$ \\
\midrule
000003 & $-61$ & $-4$ & $38$ & $26$ & $23$ & $-3$ & $2$ \\
000012 & $134$ & $-31$ & $89$ & $82$ & $-4$ & $-40$ & $-1$ \\
000021 & $165$ & $-45$ & $126$ & $105$ & $3$ & $7$ & $-5$ \\
000030 & $65$ & $-48$ & $57$ & $87$ & $6$ & $16$ & $3$ \\
000102 & $-15$ & $16$ & $13$ & $-5$ & $8$ & $-68$ & $-2$ \\
000111 & $164$ & $-78$ & $161$ & $51$ & $0$ & $-46$ & $-20$ \\
000120 & $22$ & $-103$ & $39$ & $6$ & $-100$ & $-123$ & $5$ \\
000201 & $27$ & $49$ & $61$ & $52$ & $32$ & $-39$ & $9$ \\
000210 & $-38$ & $86$ & $-2$ & $-12$ & $-61$ & $-87$ & $-16$ \\
000300 & $38$ & $-38$ & $-34$ & $5$ & $7$ & $-43$ & $-5$ \\
001002 & $51$ & $65$ & $-38$ & $15$ & $-67$ & $-22$ & $-8$ \\
001011 & $27$ & $-18$ & $8$ & $-44$ & $-68$ & $-75$ & $9$ \\
001020 & $-28$ & $31$ & $5$ & $-91$ & $-14$ & $-72$ & $8$ \\
001101 & $0$ & $86$ & $36$ & $39$ & $15$ & $-66$ & $17$ \\
001110 & $89$ & $149$ & $39$ & $75$ & $115$ & $-166$ & $-6$ \\
001200 & $119$ & $2$ & $-28$ & $4$ & $-95$ & $-116$ & $-10$ \\
002001 & $27$ & $-16$ & $20$ & $-18$ & $-40$ & $41$ & $5$ \\
002010 & $-22$ & $-18$ & $19$ & $53$ & $11$ & $48$ & $-5$ \\
002100 & $36$ & $55$ & $22$ & $11$ & $-75$ & $27$ & $-5$ \\
003000 & $7$ & $3$ & $-6$ & $-28$ & $-35$ & $-24$ & $1$ \\
010002 & $-31$ & $89$ & $86$ & $-6$ & $92$ & $15$ & $1$ \\
010011 & $-66$ & $-59$ & $-73$ & $-22$ & $-32$ & $-100$ & $10$ \\
010020 & $27$ & $21$ & $103$ & $90$ & $70$ & $89$ & $0$ \\
010101 & $-83$ & $40$ & $-101$ & $35$ & $-43$ & $23$ & $-10$ \\
010110 & $20$ & $53$ & $-17$ & $-66$ & $44$ & $85$ & $9$ \\
010200 & $57$ & $39$ & $54$ & $41$ & $67$ & $-73$ & $-9$ \\
011001 & $16$ & $144$ & $104$ & $-78$ & $-100$ & $-180$ & $-8$ \\
011010 & $-191$ & $123$ & $-91$ & $-48$ & $-59$ & $179$ & $0$ \\
011100 & $32$ & $112$ & $-61$ & $12$ & $-16$ & $45$ & $3$ \\
012000 & $205$ & $-75$ & $-22$ & $13$ & $15$ & $-102$ & $5$ \\
020001 & $118$ & $33$ & $21$ & $35$ & $-75$ & $-104$ & $-15$ \\
020010 & $-129$ & $20$ & $-53$ & $-74$ & $-33$ & $178$ & $8$ \\
020100 & $-19$ & $9$ & $-62$ & $-41$ & $71$ & $-68$ & $2$ \\
021000 & $-93$ & $22$ & $70$ & $-24$ & $89$ & $-136$ & $7$ \\
030000 & $-81$ & $-4$ & $-40$ & $-25$ & $8$ & $-57$ & $0$ \\
100002 & $78$ & $-38$ & $-3$ & $112$ & $-31$ & $39$ & $7$ \\
100011 & $73$ & $17$ & $47$ & $-226$ & $-75$ & $-118$ & $7$ \\
100020 & $29$ & $-31$ & $86$ & $-77$ & $-80$ & $-80$ & $6$ \\
100101 & $-56$ & $84$ & $115$ & $45$ & $-151$ & $-78$ & $-23$ \\
100110 & $37$ & $-89$ & $-120$ & $-62$ & $23$ & $222$ & $4$ \\
100200 & $11$ & $-86$ & $62$ & $-55$ & $83$ & $-86$ & $2$ \\
101001 & $-40$ & $58$ & $21$ & $-7$ & $10$ & $-34$ & $-22$ \\
101010 & $58$ & $23$ & $6$ & $-26$ & $-73$ & $-16$ & $6$ \\
101100 & $27$ & $-63$ & $44$ & $-103$ & $76$ & $-198$ & $18$ \\
102000 & $-32$ & $-84$ & $4$ & $-68$ & $21$ & $-48$ & $6$ \\
110001 & $16$ & $-214$ & $-72$ & $57$ & $-20$ & $37$ & $-2$ \\
110010 & $-67$ & $93$ & $-17$ & $-11$ & $11$ & $138$ & $12$ \\
110100 & $-72$ & $81$ & $-6$ & $-15$ & $78$ & $-17$ & $-5$ \\
111000 & $-26$ & $77$ & $-143$ & $159$ & $190$ & $110$ & $-1$ \\
120000 & $33$ & $92$ & $-27$ & $-22$ & $100$ & $93$ & $1$ \\
200001 & $39$ & $-68$ & $32$ & $63$ & $6$ & $-76$ & $-1$ \\
200010 & $-5$ & $39$ & $19$ & $28$ & $-72$ & $-103$ & $7$ \\
200100 & $-3$ & $18$ & $-21$ & $-75$ & $-31$ & $10$ & $-3$ \\
201000 & $-3$ & $35$ & $19$ & $-26$ & $-1$ & $5$ & $-4$ \\
210000 & $-24$ & $-70$ & $-19$ & $112$ & $-1$ & $20$ & $5$ \\
300000 & $5$ & $30$ & $1$ & $18$ & $4$ & $-28$ & $-2$ \\
\bottomrule
\end{tabular}\end{minipage}\hfill
\begin{minipage}[t]{0.49\textwidth}\centering
{\small factor $\sin\alpha$: the cubic form $w^{(1)}$}\\[3pt]
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $w^{(1)}_{1}$ & $w^{(1)}_{2}$ & $w^{(1)}_{3}$ & $w^{(1)}_{4}$ & $w^{(1)}_{5}$ & $w^{(1)}_{6}$ & $w^{(1)}_{7}$ \\
\midrule
000003 & $200$ & $-31$ & $-250$ & $-110$ & $-66$ & $13$ & $-41$ \\
000012 & $-431$ & $310$ & $-112$ & $-478$ & $-82$ & $252$ & $-100$ \\
000021 & $-680$ & $-13$ & $-717$ & $-512$ & $53$ & $-32$ & $-143$ \\
000030 & $-320$ & $155$ & $-125$ & $-493$ & $51$ & $-133$ & $-91$ \\
000102 & $-31$ & $-83$ & $-215$ & $-64$ & $161$ & $280$ & $34$ \\
000111 & $-569$ & $329$ & $-564$ & $-197$ & $426$ & $154$ & $156$ \\
000120 & $-127$ & $376$ & $-240$ & $-31$ & $557$ & $375$ & $81$ \\
000201 & $-28$ & $-283$ & $-460$ & $-306$ & $0$ & $238$ & $-17$ \\
000210 & $102$ & $-399$ & $256$ & $-151$ & $267$ & $377$ & $227$ \\
000300 & $-188$ & $152$ & $42$ & $-69$ & $133$ & $155$ & $-17$ \\
001002 & $-89$ & $-203$ & $275$ & $-6$ & $405$ & $174$ & $144$ \\
001011 & $-68$ & $-139$ & $83$ & $325$ & $166$ & $-92$ & $4$ \\
001020 & $220$ & $-218$ & $-10$ & $549$ & $-7$ & $440$ & $-49$ \\
001101 & $-1$ & $-270$ & $-88$ & $-67$ & $-284$ & $386$ & $-77$ \\
001110 & $-422$ & $-580$ & $15$ & $-393$ & $-570$ & $698$ & $123$ \\
001200 & $-407$ & $26$ & $98$ & $156$ & $305$ & $402$ & $201$ \\
002001 & $-139$ & $44$ & $-197$ & $78$ & $105$ & $-139$ & $1$ \\
002010 & $110$ & $-72$ & $75$ & $-409$ & $-176$ & $-104$ & $-5$ \\
002100 & $-114$ & $-145$ & $28$ & $-65$ & $513$ & $-223$ & $-52$ \\
003000 & $-16$ & $33$ & $10$ & $-48$ & $246$ & $135$ & $26$ \\
010002 & $147$ & $-442$ & $-236$ & $148$ & $-332$ & $-183$ & $15$ \\
010011 & $250$ & $276$ & $0$ & $-89$ & $126$ & $270$ & $-37$ \\
010020 & $-294$ & $-196$ & $-270$ & $-410$ & $-326$ & $-428$ & $159$ \\
010101 & $433$ & $-428$ & $213$ & $-243$ & $238$ & $-421$ & $-165$ \\
010110 & $145$ & $-146$ & $82$ & $-74$ & $-301$ & $-447$ & $178$ \\
010200 & $-171$ & $-237$ & $5$ & $-129$ & $-355$ & $350$ & $-11$ \\
011001 & $-123$ & $-641$ & $-302$ & $173$ & $628$ & $370$ & $2$ \\
011010 & $309$ & $-478$ & $372$ & $170$ & $-52$ & $-615$ & $159$ \\
011100 & $-400$ & $-634$ & $-53$ & $-297$ & $-73$ & $-173$ & $135$ \\
012000 & $-691$ & $195$ & $155$ & $-171$ & $326$ & $293$ & $-129$ \\
020001 & $-633$ & $-63$ & $-56$ & $-251$ & $79$ & $427$ & $108$ \\
020010 & $417$ & $-173$ & $473$ & $312$ & $318$ & $-641$ & $-109$ \\
020100 & $-96$ & $176$ & $340$ & $190$ & $-255$ & $375$ & $204$ \\
021000 & $385$ & $-217$ & $-30$ & $397$ & $-329$ & $603$ & $-211$ \\
030000 & $338$ & $-47$ & $146$ & $23$ & $151$ & $280$ & $-64$ \\
100002 & $-530$ & $139$ & $151$ & $-370$ & $14$ & $-263$ & $26$ \\
100011 & $-149$ & $40$ & $-354$ & $856$ & $356$ & $507$ & $3$ \\
100020 & $-270$ & $321$ & $-236$ & $208$ & $211$ & $279$ & $-7$ \\
100101 & $192$ & $-305$ & $-321$ & $-314$ & $659$ & $231$ & $182$ \\
100110 & $-152$ & $211$ & $504$ & $221$ & $-117$ & $-1092$ & $-117$ \\
100200 & $-146$ & $335$ & $2$ & $145$ & $-283$ & $254$ & $-22$ \\
101001 & $331$ & $-238$ & $6$ & $89$ & $-3$ & $26$ & $228$ \\
101010 & $-396$ & $398$ & $-69$ & $94$ & $195$ & $-3$ & $-89$ \\
101100 & $-187$ & $236$ & $-75$ & $136$ & $-467$ & $655$ & $-102$ \\
102000 & $-80$ & $155$ & $17$ & $377$ & $-178$ & $276$ & $-52$ \\
110001 & $-184$ & $879$ & $473$ & $-302$ & $196$ & $-220$ & $15$ \\
110010 & $313$ & $-283$ & $330$ & $20$ & $-51$ & $-713$ & $-398$ \\
110100 & $346$ & $-305$ & $300$ & $183$ & $-85$ & $-35$ & $-10$ \\
111000 & $-9$ & $-184$ & $829$ & $-744$ & $-769$ & $-538$ & $-236$ \\
120000 & $-263$ & $-456$ & $27$ & $95$ & $-354$ & $-270$ & $-273$ \\
200001 & $-326$ & $173$ & $-138$ & $-155$ & $-128$ & $312$ & $109$ \\
200010 & $-16$ & $-145$ & $102$ & $-78$ & $360$ & $252$ & $-128$ \\
200100 & $-54$ & $71$ & $104$ & $348$ & $100$ & $-188$ & $-79$ \\
201000 & $30$ & $24$ & $-124$ & $-98$ & $59$ & $9$ & $-56$ \\
210000 & $-80$ & $254$ & $-66$ & $-364$ & $235$ & $62$ & $-158$ \\
300000 & $-203$ & $-181$ & $84$ & $40$ & $-10$ & $108$ & $64$ \\
\bottomrule
\end{tabular}\end{minipage}
\caption{\small The field $w=w^{(0)}+\sin\alpha\,w^{(1)}+\sin^2\!\alpha\,w^{(2)}+\cos\alpha\,w^{(3)}+\cos\alpha\sin\alpha\,w^{(4)}$ of
\eqref{eq:w}, where $w^{(j)}(y)=\frac{1}{100}\sum_a w^{(j)}_a\,y^a$: the integer rows $w^{(j)}_a$ for $j=0,1$. Continued on the next page.}\label{tab:w}
\end{table}

\begin{table}[p]\centering\scriptsize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.88}
\begin{minipage}[t]{0.49\textwidth}\centering
{\small factor $\sin^2\alpha$: the cubic form $w^{(2)}$}\\[3pt]
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $w^{(2)}_{1}$ & $w^{(2)}_{2}$ & $w^{(2)}_{3}$ & $w^{(2)}_{4}$ & $w^{(2)}_{5}$ & $w^{(2)}_{6}$ & $w^{(2)}_{7}$ \\
\midrule
000003 & $-172$ & $-36$ & $125$ & $-38$ & $-9$ & $88$ & $13$ \\
000012 & $329$ & $-353$ & $126$ & $368$ & $297$ & $-235$ & $88$ \\
000021 & $399$ & $-38$ & $242$ & $345$ & $-176$ & $81$ & $273$ \\
000030 & $152$ & $-25$ & $163$ & $159$ & $-61$ & $191$ & $40$ \\
000102 & $-2$ & $19$ & $79$ & $263$ & $-15$ & $-125$ & $52$ \\
000111 & $201$ & $-193$ & $235$ & $131$ & $-451$ & $-137$ & $-221$ \\
000120 & $182$ & $-49$ & $147$ & $45$ & $-132$ & $-290$ & $-98$ \\
000201 & $-175$ & $200$ & $155$ & $238$ & $-87$ & $-201$ & $-248$ \\
000210 & $-34$ & $159$ & $-238$ & $175$ & $-86$ & $-390$ & $-206$ \\
000300 & $24$ & $-35$ & $51$ & $30$ & $-45$ & $-57$ & $83$ \\
001002 & $-173$ & $295$ & $-96$ & $100$ & $-342$ & $-58$ & $-223$ \\
001011 & $362$ & $101$ & $-33$ & $-211$ & $118$ & $268$ & $-226$ \\
001020 & $-275$ & $227$ & $71$ & $-507$ & $36$ & $-293$ & $178$ \\
001101 & $-47$ & $25$ & $-45$ & $109$ & $228$ & $-328$ & $-140$ \\
001110 & $314$ & $163$ & $-200$ & $336$ & $356$ & $-213$ & $-95$ \\
001200 & $121$ & $-18$ & $-10$ & $-211$ & $-239$ & $-133$ & $-396$ \\
002001 & $103$ & $5$ & $126$ & $-94$ & $42$ & $168$ & $-126$ \\
002010 & $-103$ & $-79$ & $-57$ & $311$ & $210$ & $-172$ & $157$ \\
002100 & $-42$ & $105$ & $-75$ & $86$ & $-337$ & $175$ & $169$ \\
003000 & $135$ & $-23$ & $91$ & $147$ & $-147$ & $-22$ & $-111$ \\
010002 & $-159$ & $232$ & $-156$ & $-50$ & $260$ & $296$ & $-124$ \\
010011 & $-117$ & $-88$ & $136$ & $-21$ & $14$ & $-110$ & $-353$ \\
010020 & $348$ & $97$ & $31$ & $240$ & $339$ & $314$ & $-137$ \\
010101 & $-436$ & $277$ & $192$ & $257$ & $-124$ & $315$ & $231$ \\
010110 & $-312$ & $-51$ & $-252$ & $223$ & $3$ & $426$ & $-208$ \\
010200 & $112$ & $131$ & $-128$ & $5$ & $213$ & $-85$ & $-104$ \\
011001 & $17$ & $397$ & $151$ & $-66$ & $-277$ & $-72$ & $-238$ \\
011010 & $396$ & $42$ & $-216$ & $84$ & $267$ & $179$ & $43$ \\
011100 & $99$ & $264$ & $-17$ & $248$ & $-150$ & $211$ & $-268$ \\
012000 & $179$ & $-305$ & $-199$ & $169$ & $-264$ & $-164$ & $37$ \\
020001 & $390$ & $-23$ & $-31$ & $219$ & $140$ & $-167$ & $-192$ \\
020010 & $-190$ & $125$ & $-241$ & $-162$ & $-142$ & $499$ & $337$ \\
020100 & $55$ & $-57$ & $-336$ & $-137$ & $114$ & $-201$ & $-269$ \\
021000 & $-142$ & $81$ & $-70$ & $-264$ & $7$ & $-245$ & $353$ \\
030000 & $-121$ & $53$ & $3$ & $-94$ & $-89$ & $-200$ & $63$ \\
100002 & $273$ & $-173$ & $-49$ & $286$ & $-15$ & $187$ & $-10$ \\
100011 & $307$ & $202$ & $495$ & $-673$ & $-363$ & $-331$ & $101$ \\
100020 & $64$ & $-363$ & $213$ & $-64$ & $13$ & $-150$ & $-234$ \\
100101 & $-212$ & $20$ & $266$ & $384$ & $-334$ & $-84$ & $-272$ \\
100110 & $25$ & $-155$ & $-467$ & $-110$ & $152$ & $750$ & $357$ \\
100200 & $120$ & $-172$ & $-58$ & $9$ & $41$ & $-35$ & $-14$ \\
101001 & $-175$ & $363$ & $20$ & $-292$ & $-114$ & $53$ & $86$ \\
101010 & $245$ & $-613$ & $53$ & $-41$ & $-69$ & $-110$ & $-24$ \\
101100 & $211$ & $45$ & $-24$ & $-217$ & $415$ & $-363$ & $86$ \\
102000 & $98$ & $2$ & $-26$ & $-284$ & $86$ & $-111$ & $167$ \\
110001 & $78$ & $-482$ & $-332$ & $164$ & $-259$ & $201$ & $-268$ \\
110010 & $-186$ & $39$ & $-118$ & $-3$ & $52$ & $387$ & $393$ \\
110100 & $-55$ & $25$ & $-5$ & $-48$ & $219$ & $-26$ & $200$ \\
111000 & $17$ & $258$ & $-386$ & $-7$ & $389$ & $312$ & $495$ \\
120000 & $283$ & $246$ & $-100$ & $68$ & $173$ & $186$ & $331$ \\
200001 & $255$ & $97$ & $181$ & $-31$ & $89$ & $-157$ & $-215$ \\
200010 & $3$ & $-39$ & $27$ & $87$ & $-129$ & $-131$ & $98$ \\
200100 & $42$ & $-103$ & $-143$ & $-201$ & $-99$ & $148$ & $189$ \\
201000 & $-8$ & $-58$ & $70$ & $224$ & $38$ & $-4$ & $-10$ \\
210000 & $181$ & $-162$ & $296$ & $145$ & $-288$ & $21$ & $53$ \\
300000 & $88$ & $119$ & $0$ & $-51$ & $-87$ & $-60$ & $-80$ \\
\bottomrule
\end{tabular}\end{minipage}\hfill
\begin{minipage}[t]{0.49\textwidth}\centering
{\small factor $\cos\alpha$: the quadratic form $w^{(3)}$}\\[3pt]
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $w^{(3)}_{1}$ & $w^{(3)}_{2}$ & $w^{(3)}_{3}$ & $w^{(3)}_{4}$ & $w^{(3)}_{5}$ & $w^{(3)}_{6}$ & $w^{(3)}_{7}$ \\
\midrule
000002 & $8$ & $12$ & $27$ & $-14$ & $5$ & $0$ & $85$ \\
000011 & $16$ & $57$ & $44$ & $-22$ & $-3$ & $23$ & $-10$ \\
000020 & $23$ & $18$ & $24$ & $-24$ & $9$ & $11$ & $89$ \\
000101 & $-6$ & $-31$ & $-8$ & $18$ & $63$ & $-35$ & $3$ \\
000110 & $48$ & $-14$ & $-58$ & $28$ & $-2$ & $-13$ & $2$ \\
000200 & $-11$ & $-28$ & $-42$ & $-34$ & $-38$ & $-3$ & $78$ \\
001001 & $29$ & $-7$ & $-35$ & $77$ & $-15$ & $-17$ & $-7$ \\
001010 & $25$ & $37$ & $5$ & $31$ & $-24$ & $11$ & $-1$ \\
001100 & $-16$ & $21$ & $-23$ & $28$ & $35$ & $-51$ & $-3$ \\
002000 & $-16$ & $-45$ & $1$ & $-40$ & $-9$ & $20$ & $82$ \\
010001 & $17$ & $29$ & $26$ & $4$ & $15$ & $-7$ & $-3$ \\
010010 & $-30$ & $-15$ & $-47$ & $-55$ & $-27$ & $-48$ & $-2$ \\
010100 & $24$ & $-6$ & $-130$ & $-43$ & $-7$ & $0$ & $-13$ \\
011000 & $-64$ & $25$ & $53$ & $24$ & $-22$ & $-24$ & $4$ \\
020000 & $-15$ & $-49$ & $17$ & $-18$ & $-9$ & $-24$ & $81$ \\
100001 & $46$ & $20$ & $-3$ & $25$ & $8$ & $-10$ & $1$ \\
100010 & $-13$ & $12$ & $31$ & $7$ & $-18$ & $-10$ & $5$ \\
100100 & $-23$ & $-26$ & $51$ & $18$ & $11$ & $-8$ & $0$ \\
101000 & $-22$ & $30$ & $45$ & $20$ & $-63$ & $-35$ & $3$ \\
110000 & $-55$ & $20$ & $51$ & $-34$ & $39$ & $-21$ & $3$ \\
200000 & $7$ & $17$ & $-8$ & $-12$ & $13$ & $-5$ & $82$ \\
\bottomrule
\end{tabular}

\vspace{14pt}
{\small factor $\cos\alpha\sin\alpha$: the quadratic form $w^{(4)}$}\\[3pt]
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $w^{(4)}_{1}$ & $w^{(4)}_{2}$ & $w^{(4)}_{3}$ & $w^{(4)}_{4}$ & $w^{(4)}_{5}$ & $w^{(4)}_{6}$ & $w^{(4)}_{7}$ \\
\midrule
000002 & $-19$ & $-41$ & $-7$ & $-21$ & $49$ & $14$ & $23$ \\
000011 & $33$ & $-1$ & $-48$ & $18$ & $-8$ & $-113$ & $94$ \\
000020 & $-30$ & $47$ & $-45$ & $1$ & $-23$ & $-22$ & $-45$ \\
000101 & $-14$ & $128$ & $-12$ & $20$ & $-67$ & $32$ & $21$ \\
000110 & $13$ & $3$ & $82$ & $25$ & $15$ & $-50$ & $-20$ \\
000200 & $7$ & $6$ & $47$ & $-44$ & $64$ & $20$ & $-20$ \\
001001 & $25$ & $79$ & $112$ & $-163$ & $-18$ & $1$ & $70$ \\
001010 & $-68$ & $-57$ & $-53$ & $-94$ & $-45$ & $-34$ & $-8$ \\
001100 & $82$ & $66$ & $-83$ & $53$ & $-13$ & $71$ & $-15$ \\
002000 & $37$ & $25$ & $26$ & $35$ & $40$ & $-89$ & $8$ \\
010001 & $-46$ & $24$ & $16$ & $-94$ & $-18$ & $1$ & $-13$ \\
010010 & $40$ & $93$ & $42$ & $57$ & $73$ & $-76$ & $-84$ \\
010100 & $-22$ & $-15$ & $87$ & $113$ & $21$ & $-8$ & $2$ \\
011000 & $175$ & $-29$ & $-183$ & $0$ & $58$ & $-51$ & $-93$ \\
020000 & $49$ & $-50$ & $-59$ & $51$ & $36$ & $55$ & $-6$ \\
100001 & $-64$ & $-25$ & $63$ & $-49$ & $-22$ & $-25$ & $-17$ \\
100010 & $62$ & $-46$ & $-2$ & $-24$ & $103$ & $-20$ & $-75$ \\
100100 & $38$ & $71$ & $-15$ & $14$ & $-3$ & $77$ & $30$ \\
101000 & $9$ & $-107$ & $-39$ & $3$ & $115$ & $34$ & $10$ \\
110000 & $-114$ & $-144$ & $-122$ & $61$ & $-20$ & $71$ & $-52$ \\
200000 & $34$ & $-6$ & $34$ & $-67$ & $-23$ & $28$ & $-2$ \\
\bottomrule
\end{tabular}\end{minipage}
\caption*{\small Table~\ref{tab:w}, continued: the integer rows $w^{(j)}_a$ for $j=2,3,4$.}
\end{table}

\begin{table}[p]\centering\scriptsize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.88}
\begin{minipage}[t]{0.49\textwidth}\centering
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $E_{1}$ & $E_{2}$ & $E_{3}$ & $E_{4}$ & $E_{5}$ & $E_{6}$ & $E_{7}$ \\
\midrule
000001 & $1$ & $-4$ & $3$ & $0$ & $-2$ & $0$ & $0$ \\
000010 & $-3$ & $2$ & $1$ & $2$ & $1$ & $-1$ & $8$ \\
000100 & $0$ & $-3$ & $-3$ & $-1$ & $-5$ & $0$ & $1$ \\
001000 & $-2$ & $1$ & $0$ & $-1$ & $-3$ & $-4$ & $2$ \\
010000 & $-2$ & $0$ & $0$ & $3$ & $-4$ & $1$ & $-4$ \\
100000 & $-1$ & $-1$ & $0$ & $2$ & $0$ & $-3$ & $3$ \\
000002 & $-1$ & $0$ & $-1$ & $-1$ & $0$ & $-1$ & $1$ \\
000011 & $0$ & $2$ & $0$ & $0$ & $1$ & $1$ & $1$ \\
000020 & $-1$ & $0$ & $0$ & $1$ & $1$ & $-1$ & $1$ \\
000101 & $1$ & $2$ & $0$ & $-1$ & $0$ & $0$ & $0$ \\
000110 & $1$ & $2$ & $1$ & $2$ & $0$ & $0$ & $-2$ \\
000200 & $1$ & $0$ & $0$ & $1$ & $-1$ & $1$ & $-2$ \\
001001 & $-1$ & $3$ & $-1$ & $1$ & $2$ & $0$ & $0$ \\
001010 & $-2$ & $-1$ & $1$ & $2$ & $1$ & $-1$ & $-1$ \\
001100 & $1$ & $0$ & $0$ & $1$ & $1$ & $0$ & $-1$ \\
002000 & $0$ & $0$ & $1$ & $-1$ & $1$ & $1$ & $-1$ \\
010001 & $1$ & $-1$ & $1$ & $3$ & $0$ & $2$ & $-2$ \\
010010 & $-1$ & $0$ & $-3$ & $0$ & $0$ & $0$ & $-1$ \\
010100 & $0$ & $-3$ & $0$ & $0$ & $-2$ & $-2$ & $2$ \\
011000 & $0$ & $-1$ & $0$ & $0$ & $2$ & $-3$ & $1$ \\
020000 & $-1$ & $0$ & $-1$ & $-1$ & $-1$ & $0$ & $1$ \\
100001 & $-1$ & $0$ & $-3$ & $-1$ & $-3$ & $0$ & $1$ \\
100010 & $1$ & $-2$ & $-1$ & $-1$ & $0$ & $2$ & $0$ \\
100100 & $0$ & $-1$ & $-3$ & $0$ & $2$ & $-1$ & $-3$ \\
101000 & $1$ & $0$ & $-1$ & $4$ & $0$ & $3$ & $-2$ \\
110000 & $-1$ & $3$ & $1$ & $0$ & $1$ & $2$ & $-3$ \\
200000 & $2$ & $0$ & $1$ & $1$ & $0$ & $-1$ & $2$ \\
000003 & $-1$ & $0$ & $4$ & $-1$ & $1$ & $0$ & $1$ \\
000012 & $0$ & $-1$ & $0$ & $2$ & $2$ & $0$ & $3$ \\
000021 & $1$ & $-1$ & $2$ & $3$ & $2$ & $-1$ & $0$ \\
000030 & $-3$ & $1$ & $-1$ & $1$ & $-1$ & $-2$ & $3$ \\
000102 & $2$ & $2$ & $2$ & $2$ & $-1$ & $0$ & $3$ \\
000111 & $1$ & $6$ & $-2$ & $0$ & $1$ & $0$ & $-1$ \\
000120 & $-1$ & $-7$ & $-6$ & $5$ & $-5$ & $-1$ & $-2$ \\
000201 & $3$ & $-2$ & $-2$ & $1$ & $0$ & $-1$ & $-2$ \\
000210 & $-2$ & $2$ & $-1$ & $-3$ & $0$ & $-1$ & $0$ \\
000300 & $0$ & $-1$ & $-2$ & $-2$ & $-1$ & $-1$ & $0$ \\
001002 & $1$ & $2$ & $2$ & $1$ & $-3$ & $-3$ & $2$ \\
001011 & $4$ & $6$ & $4$ & $-2$ & $2$ & $0$ & $-5$ \\
001020 & $2$ & $-2$ & $2$ & $1$ & $0$ & $-1$ & $2$ \\
001101 & $4$ & $2$ & $2$ & $0$ & $2$ & $1$ & $-1$ \\
001110 & $1$ & $0$ & $-10$ & $6$ & $-1$ & $0$ & $-2$ \\
\bottomrule
\end{tabular}\end{minipage}\hfill
\begin{minipage}[t]{0.49\textwidth}\centering
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $E_{1}$ & $E_{2}$ & $E_{3}$ & $E_{4}$ & $E_{5}$ & $E_{6}$ & $E_{7}$ \\
\midrule
001200 & $1$ & $3$ & $-3$ & $-2$ & $3$ & $-3$ & $-1$ \\
002001 & $-1$ & $-5$ & $-1$ & $0$ & $-2$ & $0$ & $0$ \\
002010 & $2$ & $0$ & $2$ & $-1$ & $2$ & $0$ & $5$ \\
002100 & $1$ & $-1$ & $-1$ & $-2$ & $-3$ & $0$ & $0$ \\
003000 & $-2$ & $0$ & $-1$ & $-1$ & $-2$ & $-1$ & $2$ \\
010002 & $-3$ & $0$ & $-1$ & $2$ & $-3$ & $-2$ & $-3$ \\
010011 & $-3$ & $-1$ & $5$ & $1$ & $2$ & $4$ & $-4$ \\
010020 & $2$ & $-7$ & $0$ & $3$ & $-2$ & $-5$ & $1$ \\
010101 & $-1$ & $-5$ & $3$ & $-3$ & $-2$ & $-5$ & $6$ \\
010110 & $1$ & $2$ & $3$ & $1$ & $-1$ & $5$ & $-4$ \\
010200 & $-3$ & $0$ & $-2$ & $6$ & $0$ & $4$ & $-3$ \\
011001 & $0$ & $-1$ & $5$ & $-6$ & $2$ & $-5$ & $7$ \\
011010 & $8$ & $6$ & $8$ & $1$ & $2$ & $-1$ & $0$ \\
011100 & $8$ & $3$ & $2$ & $0$ & $0$ & $0$ & $6$ \\
012000 & $2$ & $1$ & $3$ & $-3$ & $-7$ & $3$ & $4$ \\
020001 & $-4$ & $-2$ & $-1$ & $2$ & $-2$ & $2$ & $-2$ \\
020010 & $3$ & $-3$ & $0$ & $5$ & $2$ & $1$ & $0$ \\
020100 & $2$ & $-1$ & $3$ & $0$ & $-2$ & $2$ & $1$ \\
021000 & $1$ & $4$ & $3$ & $-5$ & $-4$ & $0$ & $3$ \\
030000 & $0$ & $0$ & $-1$ & $1$ & $-1$ & $3$ & $-3$ \\
100002 & $1$ & $5$ & $-1$ & $1$ & $-5$ & $2$ & $2$ \\
100011 & $-3$ & $3$ & $6$ & $0$ & $-2$ & $5$ & $4$ \\
100020 & $-3$ & $-2$ & $-2$ & $4$ & $5$ & $2$ & $-1$ \\
100101 & $-6$ & $-4$ & $0$ & $-2$ & $6$ & $-2$ & $2$ \\
100110 & $7$ & $4$ & $0$ & $6$ & $4$ & $1$ & $4$ \\
100200 & $3$ & $0$ & $-3$ & $5$ & $-2$ & $0$ & $-1$ \\
101001 & $2$ & $-3$ & $-4$ & $4$ & $5$ & $-1$ & $0$ \\
101010 & $-1$ & $-3$ & $-1$ & $0$ & $-7$ & $-8$ & $1$ \\
101100 & $8$ & $5$ & $1$ & $2$ & $-1$ & $-2$ & $0$ \\
102000 & $-4$ & $-1$ & $2$ & $-3$ & $-1$ & $0$ & $-2$ \\
110001 & $0$ & $1$ & $-2$ & $-5$ & $-6$ & $0$ & $2$ \\
110010 & $-5$ & $-5$ & $-5$ & $-4$ & $-5$ & $-1$ & $-3$ \\
110100 & $4$ & $1$ & $-3$ & $-1$ & $5$ & $-7$ & $1$ \\
111000 & $2$ & $3$ & $-4$ & $3$ & $8$ & $-6$ & $-2$ \\
120000 & $0$ & $1$ & $2$ & $-1$ & $-1$ & $-2$ & $3$ \\
200001 & $3$ & $-3$ & $2$ & $-6$ & $-1$ & $-1$ & $3$ \\
200010 & $-2$ & $4$ & $0$ & $-2$ & $0$ & $3$ & $5$ \\
200100 & $-5$ & $0$ & $-5$ & $0$ & $-3$ & $2$ & $-2$ \\
201000 & $-2$ & $-3$ & $-4$ & $6$ & $-2$ & $0$ & $-5$ \\
210000 & $-3$ & $2$ & $4$ & $2$ & $3$ & $1$ & $0$ \\
300000 & $0$ & $-1$ & $0$ & $1$ & $0$ & $-3$ & $3$ \\
\bottomrule
\end{tabular}\end{minipage}
\caption{\small The map $E(y)=\frac{1}{10}\sum_{1\le\abs a\le4}E_a\,y^a$ of Remark~\ref{rem:eversion}: the integer rows $E_a=(E_1,\dots,E_7)\in\Z^7$ for $\abs a\le3$. Continued on the next page.}\label{tab:E}
\end{table}

\begin{table}[p]\centering\scriptsize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.88}
\begin{minipage}[t]{0.49\textwidth}\centering
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $E_{1}$ & $E_{2}$ & $E_{3}$ & $E_{4}$ & $E_{5}$ & $E_{6}$ & $E_{7}$ \\
\midrule
000004 & $-1$ & $-1$ & $-1$ & $0$ & $0$ & $1$ & $0$ \\
000013 & $0$ & $1$ & $2$ & $0$ & $2$ & $0$ & $1$ \\
000022 & $-2$ & $0$ & $-3$ & $3$ & $0$ & $-2$ & $1$ \\
000031 & $1$ & $0$ & $1$ & $-1$ & $1$ & $3$ & $3$ \\
000040 & $-1$ & $-1$ & $0$ & $1$ & $1$ & $-1$ & $0$ \\
000103 & $1$ & $2$ & $0$ & $-1$ & $0$ & $-1$ & $3$ \\
000112 & $1$ & $2$ & $-4$ & $-1$ & $-3$ & $0$ & $2$ \\
000121 & $-1$ & $0$ & $0$ & $1$ & $-2$ & $-1$ & $1$ \\
000130 & $1$ & $0$ & $-1$ & $1$ & $1$ & $1$ & $-3$ \\
000202 & $-1$ & $-2$ & $-1$ & $-1$ & $-1$ & $-1$ & $-2$ \\
000211 & $-2$ & $0$ & $1$ & $-3$ & $3$ & $2$ & $2$ \\
000220 & $1$ & $2$ & $0$ & $-1$ & $1$ & $-2$ & $2$ \\
000301 & $0$ & $-1$ & $1$ & $-2$ & $1$ & $0$ & $1$ \\
000310 & $0$ & $2$ & $1$ & $3$ & $2$ & $1$ & $-2$ \\
000400 & $1$ & $0$ & $-2$ & $1$ & $0$ & $1$ & $-2$ \\
001003 & $0$ & $1$ & $0$ & $1$ & $2$ & $1$ & $1$ \\
001012 & $-4$ & $0$ & $0$ & $2$ & $0$ & $-2$ & $-4$ \\
001021 & $1$ & $0$ & $0$ & $0$ & $1$ & $-4$ & $-4$ \\
001030 & $-1$ & $-1$ & $-1$ & $1$ & $-1$ & $0$ & $0$ \\
001102 & $0$ & $0$ & $3$ & $0$ & $1$ & $-1$ & $0$ \\
001111 & $-1$ & $2$ & $-1$ & $-2$ & $-2$ & $0$ & $-1$ \\
001120 & $-2$ & $1$ & $-4$ & $2$ & $-1$ & $-2$ & $2$ \\
001201 & $-2$ & $2$ & $-5$ & $-2$ & $3$ & $1$ & $2$ \\
001210 & $2$ & $-1$ & $4$ & $1$ & $1$ & $1$ & $-2$ \\
001300 & $1$ & $1$ & $2$ & $3$ & $0$ & $1$ & $-2$ \\
002002 & $1$ & $0$ & $2$ & $-2$ & $-2$ & $1$ & $-1$ \\
002011 & $-1$ & $2$ & $-2$ & $-2$ & $-1$ & $-2$ & $0$ \\
002020 & $0$ & $2$ & $0$ & $-1$ & $-1$ & $1$ & $-3$ \\
002101 & $-1$ & $-1$ & $0$ & $-1$ & $1$ & $0$ & $-3$ \\
002110 & $-1$ & $2$ & $2$ & $-1$ & $0$ & $1$ & $-1$ \\
002200 & $-1$ & $-1$ & $-1$ & $1$ & $-1$ & $2$ & $-1$ \\
003001 & $-2$ & $2$ & $0$ & $1$ & $1$ & $0$ & $1$ \\
003010 & $-1$ & $-2$ & $1$ & $0$ & $1$ & $1$ & $1$ \\
003100 & $2$ & $0$ & $0$ & $1$ & $-1$ & $0$ & $-1$ \\
004000 & $0$ & $0$ & $1$ & $0$ & $1$ & $1$ & $0$ \\
010003 & $1$ & $-2$ & $3$ & $1$ & $0$ & $0$ & $0$ \\
010012 & $0$ & $-1$ & $-3$ & $2$ & $2$ & $0$ & $1$ \\
010021 & $1$ & $0$ & $2$ & $4$ & $-2$ & $-3$ & $-1$ \\
010030 & $0$ & $-2$ & $-2$ & $2$ & $0$ & $1$ & $1$ \\
010102 & $1$ & $0$ & $2$ & $1$ & $0$ & $-2$ & $-1$ \\
010111 & $-4$ & $8$ & $1$ & $1$ & $2$ & $0$ & $1$ \\
010120 & $0$ & $3$ & $-3$ & $1$ & $-3$ & $0$ & $0$ \\
010201 & $0$ & $1$ & $-3$ & $4$ & $-1$ & $3$ & $-1$ \\
010210 & $-2$ & $-2$ & $2$ & $2$ & $-3$ & $3$ & $1$ \\
010300 & $-1$ & $-2$ & $-1$ & $-2$ & $0$ & $-1$ & $1$ \\
011002 & $-2$ & $2$ & $-3$ & $-2$ & $0$ & $-4$ & $-2$ \\
011011 & $3$ & $0$ & $3$ & $-3$ & $-6$ & $0$ & $2$ \\
011020 & $0$ & $3$ & $-2$ & $-1$ & $-1$ & $0$ & $-1$ \\
011101 & $3$ & $0$ & $-2$ & $4$ & $-2$ & $1$ & $-1$ \\
011110 & $-1$ & $0$ & $1$ & $-1$ & $-3$ & $-2$ & $1$ \\
011200 & $0$ & $-1$ & $1$ & $0$ & $3$ & $-2$ & $1$ \\
012001 & $1$ & $2$ & $-2$ & $2$ & $0$ & $4$ & $0$ \\
012010 & $-1$ & $0$ & $1$ & $1$ & $3$ & $0$ & $-1$ \\
012100 & $-3$ & $-3$ & $-1$ & $0$ & $-1$ & $-1$ & $-1$ \\
013000 & $-1$ & $-2$ & $1$ & $1$ & $2$ & $0$ & $1$ \\
020002 & $-1$ & $-1$ & $0$ & $-2$ & $-1$ & $-1$ & $0$ \\
020011 & $3$ & $0$ & $1$ & $0$ & $0$ & $1$ & $-2$ \\
020020 & $-1$ & $2$ & $-3$ & $0$ & $1$ & $1$ & $1$ \\
020101 & $1$ & $3$ & $-2$ & $1$ & $-3$ & $-2$ & $-2$ \\
020110 & $-5$ & $3$ & $1$ & $1$ & $-2$ & $1$ & $0$ \\
020200 & $0$ & $1$ & $1$ & $-1$ & $1$ & $1$ & $-2$ \\
021001 & $-1$ & $2$ & $0$ & $1$ & $-1$ & $2$ & $0$ \\
021010 & $-4$ & $-2$ & $-3$ & $2$ & $-1$ & $-1$ & $-3$ \\
\bottomrule
\end{tabular}\end{minipage}\hfill
\begin{minipage}[t]{0.49\textwidth}\centering
\begin{tabular}{@{}c@{\hspace{0.9em}}rrrrrrr@{}}
\toprule
$a$ & $E_{1}$ & $E_{2}$ & $E_{3}$ & $E_{4}$ & $E_{5}$ & $E_{6}$ & $E_{7}$ \\
\midrule
021100 & $-1$ & $0$ & $0$ & $-2$ & $5$ & $-1$ & $-2$ \\
022000 & $0$ & $0$ & $0$ & $0$ & $2$ & $3$ & $-1$ \\
030001 & $1$ & $0$ & $0$ & $1$ & $0$ & $1$ & $-2$ \\
030010 & $0$ & $2$ & $-2$ & $-2$ & $-2$ & $0$ & $-2$ \\
030100 & $-2$ & $-2$ & $0$ & $-2$ & $0$ & $-2$ & $2$ \\
031000 & $1$ & $-2$ & $0$ & $1$ & $4$ & $-3$ & $2$ \\
040000 & $0$ & $-1$ & $-1$ & $-1$ & $-1$ & $1$ & $1$ \\
100003 & $-1$ & $-3$ & $-1$ & $-2$ & $-1$ & $1$ & $1$ \\
100012 & $0$ & $2$ & $2$ & $-1$ & $0$ & $-1$ & $-3$ \\
100021 & $-1$ & $0$ & $-2$ & $2$ & $-4$ & $-1$ & $2$ \\
100030 & $-1$ & $-2$ & $-3$ & $0$ & $1$ & $3$ & $-2$ \\
100102 & $0$ & $-1$ & $-2$ & $-1$ & $1$ & $-2$ & $-2$ \\
100111 & $-1$ & $-5$ & $2$ & $3$ & $1$ & $-1$ & $2$ \\
100120 & $5$ & $-1$ & $-2$ & $0$ & $1$ & $-2$ & $2$ \\
100201 & $0$ & $1$ & $-2$ & $1$ & $-2$ & $5$ & $0$ \\
100210 & $-2$ & $-2$ & $-2$ & $-4$ & $-5$ & $0$ & $0$ \\
100300 & $0$ & $-1$ & $-2$ & $-2$ & $1$ & $-2$ & $0$ \\
101002 & $0$ & $-1$ & $-3$ & $-1$ & $0$ & $2$ & $2$ \\
101011 & $2$ & $1$ & $-4$ & $8$ & $-3$ & $1$ & $-6$ \\
101020 & $2$ & $0$ & $-3$ & $4$ & $0$ & $2$ & $1$ \\
101101 & $-3$ & $0$ & $-1$ & $-3$ & $-2$ & $3$ & $-2$ \\
101110 & $-1$ & $3$ & $-1$ & $-3$ & $0$ & $1$ & $-1$ \\
101200 & $-3$ & $1$ & $2$ & $2$ & $1$ & $0$ & $-3$ \\
102001 & $-3$ & $2$ & $-3$ & $-2$ & $-3$ & $-2$ & $0$ \\
102010 & $0$ & $-4$ & $-2$ & $-2$ & $-3$ & $0$ & $0$ \\
102100 & $1$ & $4$ & $-3$ & $3$ & $2$ & $-1$ & $-1$ \\
103000 & $0$ & $-1$ & $1$ & $2$ & $1$ & $2$ & $-3$ \\
110002 & $-2$ & $1$ & $0$ & $1$ & $3$ & $0$ & $1$ \\
110011 & $-1$ & $1$ & $-1$ & $-3$ & $-2$ & $-4$ & $2$ \\
110020 & $4$ & $5$ & $2$ & $0$ & $-2$ & $1$ & $-5$ \\
110101 & $4$ & $0$ & $-3$ & $2$ & $2$ & $-3$ & $2$ \\
110110 & $5$ & $4$ & $1$ & $-3$ & $3$ & $4$ & $-4$ \\
110200 & $1$ & $3$ & $2$ & $3$ & $2$ & $2$ & $-2$ \\
111001 & $0$ & $2$ & $-1$ & $-5$ & $2$ & $-1$ & $1$ \\
111010 & $-1$ & $-2$ & $-4$ & $-3$ & $1$ & $-3$ & $2$ \\
111100 & $-2$ & $2$ & $6$ & $-1$ & $-2$ & $1$ & $-1$ \\
112000 & $-2$ & $4$ & $1$ & $3$ & $0$ & $3$ & $1$ \\
120001 & $3$ & $-1$ & $-3$ & $-2$ & $0$ & $-1$ & $0$ \\
120010 & $2$ & $-1$ & $1$ & $-1$ & $0$ & $3$ & $2$ \\
120100 & $-3$ & $-1$ & $0$ & $-2$ & $3$ & $4$ & $-5$ \\
121000 & $1$ & $3$ & $-1$ & $1$ & $-1$ & $5$ & $-1$ \\
130000 & $0$ & $1$ & $0$ & $0$ & $1$ & $-1$ & $-3$ \\
200002 & $1$ & $-1$ & $-1$ & $0$ & $0$ & $-2$ & $1$ \\
200011 & $3$ & $-2$ & $-1$ & $1$ & $-2$ & $4$ & $0$ \\
200020 & $-1$ & $1$ & $0$ & $2$ & $2$ & $0$ & $1$ \\
200101 & $2$ & $1$ & $-2$ & $1$ & $1$ & $2$ & $1$ \\
200110 & $3$ & $0$ & $1$ & $5$ & $1$ & $-1$ & $-1$ \\
200200 & $-1$ & $1$ & $1$ & $0$ & $0$ & $0$ & $-2$ \\
201001 & $-2$ & $3$ & $0$ & $0$ & $0$ & $1$ & $-4$ \\
201010 & $3$ & $5$ & $3$ & $4$ & $-2$ & $-1$ & $0$ \\
201100 & $2$ & $-2$ & $0$ & $-3$ & $-2$ & $1$ & $1$ \\
202000 & $5$ & $1$ & $-1$ & $1$ & $-3$ & $-1$ & $-2$ \\
210001 & $-5$ & $-1$ & $2$ & $4$ & $1$ & $2$ & $-2$ \\
210010 & $-1$ & $3$ & $-5$ & $1$ & $0$ & $-2$ & $-2$ \\
210100 & $4$ & $0$ & $0$ & $-1$ & $-4$ & $2$ & $5$ \\
211000 & $2$ & $-1$ & $-3$ & $-4$ & $-1$ & $-1$ & $2$ \\
220000 & $0$ & $1$ & $2$ & $2$ & $0$ & $-2$ & $2$ \\
300001 & $0$ & $2$ & $0$ & $1$ & $0$ & $0$ & $1$ \\
300010 & $2$ & $-1$ & $0$ & $0$ & $3$ & $1$ & $1$ \\
300100 & $-2$ & $0$ & $-3$ & $2$ & $1$ & $0$ & $-3$ \\
301000 & $1$ & $-1$ & $-2$ & $4$ & $0$ & $1$ & $-3$ \\
310000 & $-2$ & $-1$ & $2$ & $1$ & $0$ & $1$ & $0$ \\
400000 & $1$ & $-1$ & $0$ & $0$ & $0$ & $-1$ & $2$ \\
\bottomrule
\end{tabular}\end{minipage}
\caption*{\small Table~\ref{tab:E}, continued: the integer rows $E_a$ for $\abs a=4$.}
\end{table}

\begin{table}[p]\centering\scriptsize\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{0.92}
\begin{tabular}{@{}lrl@{}}
\toprule
file & bytes & SHA-256 \\
\midrule
\texttt{z1\_p0.bin} & $16{,}326{,}763$ & \texttt{e8a4cd0b8776957c60b827084f0aacf317443294f79dfdb5c226f7934e73ed63} \\
\texttt{z1\_p1.bin} & $18{,}365{,}627$ & \texttt{296dcc4af9042e9fdf740c3118c79f2992b97cf16f55ea6f61b5ebde2ad12798} \\
\texttt{z1\_p2.bin} & $18{,}293{,}357$ & \texttt{36ae96b8ba69a60e6064371ffd97606573c285b8be492f03d39c6eda81b6a239} \\
\texttt{z1\_p3.bin} & $15{,}362{,}923$ & \texttt{720bbc3ac0fd8f0c2d981a8519b33c3e7d5d779244d2a3273abe38bcaff6d179} \\
\texttt{z2\_p0.bin} & $13{,}199{,}439$ & \texttt{d4fa41ea50662e51fb32de1919b1cb7c1fdf75598ddc06f2d729d7fe520dcb7c} \\
\texttt{z2\_p1.bin} & $11{,}883{,}395$ & \texttt{365e9ff531ff66edddd5fd1483fa6791aebeb208c28dfe6aea7f46e6a7e25473} \\
\texttt{z2\_p2.bin} & $14{,}646{,}597$ & \texttt{146d3b7528addfde9c3f563ee4d3aa2441ee6c18a4d73f819229ce2ec766d9e8} \\
\texttt{z2\_p3.bin} & $11{,}273{,}819$ & \texttt{81ca84893653c0647e56e99443793459efd12ef795fd9f978078e1d427a816d8} \\
\texttt{z0\_p0.bin} & $69{,}804{,}096$ & \texttt{09accc894875fb0897dbc7d267a32ae8f44cd844b62d9e069f437955984a074e} \\
\texttt{z0\_p1.bin} & $73{,}677{,}284$ & \texttt{a206c0bd0b19969d1f97d9f194262829190a5eca3ed6e049c11b49402c5722da} \\
\texttt{z0\_p2.bin} & $75{,}630{,}452$ & \texttt{c8960a1ccd3473ddd5c8e28b7a8d4ffbbf97d5e0848126152e74d9af67025c79} \\
\texttt{z0\_p3.bin} & $144{,}958{,}194$ & \texttt{6d9ede77a3cea56a8e69dc9a6ca4c74aa1a28927f3e110b0bc91227c9dcca85b} \\
\texttt{z0\_p4.bin} & $134{,}002{,}898$ & \texttt{32ab7485b18a2bfebcfb3d79fc305ccd35ce2c8605fca3fc4871c1f51ba50e2c} \\
\texttt{z0\_p5.bin} & $97{,}480{,}566$ & \texttt{75eaa0cbd3d2578b16446c07e20c86db8ee43e362a09e2b1fc7b0bc33782682c} \\
\texttt{z0\_p6.bin} & $150{,}465{,}264$ & \texttt{38304dc1b233ae299ad31a26faeaba87e0d549ad6462b523720e45df56cb2b2f} \\
\texttt{z0\_p7.bin} & $120{,}375{,}074$ & \texttt{69ec10bf61d940e26fc592b1ca83fcbae8bce99fd7530ea6581d30431e24c12a} \\
\texttt{z0\_p8.bin} & $61{,}309{,}502$ & \texttt{86bf9279a81e1bf203e0999600f28737d40ec075e11e8275aaf78925c35dd8ed} \\
\texttt{z0\_p9.bin} & $149{,}116{,}990$ & \texttt{79487a2f2dddbf74d41867bdbdb7c138bf360926e679a12790510cda308c1018} \\
\texttt{z0\_p10.bin} & $140{,}547{,}112$ & \texttt{57fbb83fa32122e00ad44a92c32123c6edff6190a1f61b8c1ab0785a8afea0ed} \\
\texttt{z0\_p11.bin} & $179{,}507{,}308$ & \texttt{555b4beda791f1f88a83a389dd9099e9ab123acb8032eeb999ffb0ecd16d9175} \\
\texttt{z0\_p12.bin} & $120{,}898{,}886$ & \texttt{cc82a766237e4b3211f479712238f44e8455e9b6594da64ca27f5636d6abb966} \\
\texttt{z0\_p13.bin} & $71{,}837{,}424$ & \texttt{b1fd48afd8ae1fe3c833f6fe67abf2fe01eb2d08341b00d8a84b63a6c7867a6e} \\
\texttt{z0\_p14.bin} & $143{,}303{,}782$ & \texttt{5fd0bb7bbd3ad6e932928cc7a47ba2403689ab08ef6c88ca9b8bb29ae7d3bd7f} \\
\texttt{z0\_p15.bin} & $89{,}846{,}474$ & \texttt{ad38622c140ba9db9bfde2a13088e4651323560f121ddb09331738c46b5af9a7} \\
\texttt{z0\_p16.bin} & $104{,}450{,}648$ & \texttt{6c22241a5253946975f004a641f3df3e48206a39907b77a6b7a57615bd1e2758} \\
\texttt{z0\_p17.bin} & $167{,}337{,}140$ & \texttt{e43032ac80950d714eeaa9d8be4740755de782fd4a70b925b8dd201b23feef4f} \\
\texttt{z0\_p18.bin} & $93{,}663{,}376$ & \texttt{f7f3c589c4687eb71f05934b4a9fbb67dc1ca69f3ac6a95f2011cadcde70e7f6} \\
\texttt{z0\_p19.bin} & $136{,}491{,}628$ & \texttt{970d75a928f51b4476a749df1d211f310304cf4d725444c5eb279cc153d47874} \\
\texttt{z0\_p20.bin} & $111{,}974{,}312$ & \texttt{b2f31b2b05cac6cc8cf5571f6a1cb2be59632f907e0c243712786c98f74d4c5f} \\
\texttt{z0\_p21.bin} & $73{,}736{,}014$ & \texttt{099525bfe99f7e277a964125de78ee8de71cc9975622209b020d68777af88b05} \\
\texttt{z0\_p22.bin} & $65{,}976{,}910$ & \texttt{bf5b5aa57e53b6b7a3678bbe8a49f155c02549dc9256b9197c86b37e166a1808} \\
\texttt{z0\_p23.bin} & $61{,}982{,}254$ & \texttt{e2956f5df3f57838360024825e19ae25556c8e43c53a6748da43e0e692d60174} \\
\texttt{z0\_p24.bin} & $143{,}138{,}128$ & \texttt{10c303beb45021a727ca1ca50a50772174d57733a170419c6f69ba9d8a4c03b7} \\
\texttt{z0\_p25.bin} & $270{,}726{,}750$ & \texttt{ddea05d600e17c062cff8256bdb256e6a9462df31502c9b1ca14e68faf521137} \\
\texttt{z0\_p26.bin} & $155{,}280{,}798$ & \texttt{974c79c93efd027d6778fdd9ab5a795f5ada0872842fc995a496f9e04ebbecea} \\
\texttt{z0\_p27.bin} & $105{,}241{,}758$ & \texttt{d5f18a265a681230ffa0e4b59ada133fd72bba1db274b7ada7d833ac1599fb34} \\
\texttt{z0\_p28.bin} & $106{,}519{,}784$ & \texttt{18eaa05ea1e96b6eb72131f1dea56f523e593e2800d915cd6293fe2d857987e5} \\
\texttt{z0\_p29.bin} & $85{,}495{,}702$ & \texttt{c68895fa799a7995ee939b154e69c2d055c2629bd9533b6a1344ad922a229f80} \\
\texttt{z0\_p30.bin} & $142{,}605{,}472$ & \texttt{33f1e1041aab72948b35200c5b9a8fc16f3d02b20438d07e5bf87540e3c803e5} \\
\texttt{z0\_p31.bin} & $133{,}750{,}626$ & \texttt{372a7363d575a26538b5fa99804f23bcd896cb89564749969f4128fcc05abefb} \\
\texttt{m1\_full.bin} & $2{,}664{,}769{,}491$ & \texttt{9da7b1183f85e54d7cd95b7a2ca5d099ad1b3eb3fed9803ad860ac960392b3d3} \\
\texttt{m1a\_full.bin} & $2{,}483{,}648{,}833$ & \texttt{d6bd1c46ce7bd119b9317066e60ed9628ccc66abb49ca25b7593679f4ce69d0f} \\
\texttt{m1\_full\_v2.bin} & $2{,}778{,}013{,}295$ & \texttt{99255b227085c800a5d68c234bd74a1fa3510dd76afc7bccf00cfdc9f01d096a} \\
\bottomrule
\end{tabular}
\caption{\small The certificate files. The files \texttt{z}$j$\texttt{\_p}$k$ are the certificates of \textup{(C4)} for zone $j$ ($0$ full, $1$ turning, $2$ cut-off), \texttt{m1a\_full.bin} is that of \textup{(C1)}, \texttt{m1\_full.bin} that of \textup{(C2)}, and \texttt{m1\_full\_v2.bin} its refinement for the first program.}\label{tab:certfiles}
\end{table}


\begin{thebibliography}{99}\itemsep2pt

\bibitem{Adams} J.~F.~Adams, On the non-existence of elements of Hopf invariant one, \emph{Ann.\ of Math.\ (2)}
\textbf{72} (1960), 20--104.

\bibitem{Apery} F.~Ap\'ery, La surface de Boy, \emph{Adv.\ Math.}\ \textbf{61} (1986), 185--266.

\bibitem{Banchoff} T.~F.~Banchoff, Triple points and surgery of immersed surfaces, \emph{Proc.\ Amer.\ Math.\
Soc.}\ \textbf{46} (1974), 407--413.

\bibitem{Bott} R.~Bott, The stable homotopy of the classical groups, \emph{Ann.\ of Math.\ (2)} \textbf{70}
(1959), 313--337.

\bibitem{Boy} W.~Boy, \"Uber die Curvatura integra und die Topologie geschlossener Fl\"achen, \emph{Math.\
Ann.}\ \textbf{57} (1903), 151--184.

\bibitem{Brehm} U.~Brehm, How to build minimal polyhedral models of the Boy surface, \emph{Math.\
Intelligencer} \textbf{12} (1990), no.~4, 51--56.

\bibitem{Eccles} P.~J.~Eccles, Codimension one immersions and the Kervaire invariant one problem,
\emph{Math.\ Proc.\ Cambridge Philos.\ Soc.}\ \textbf{90} (1981), 483--493.

\bibitem{GSY} D.~Guyer, S.~Steinerberger and Y.~Yang, An efficient triangulation of $\RP^5$, preprint,
arXiv:2603.07808, 2026.

\bibitem{Hirsch} M.~W.~Hirsch, Immersions of manifolds, \emph{Trans.\ Amer.\ Math.\ Soc.}\ \textbf{93} (1959),
242--276.

\bibitem{MS} J.~W.~Milnor and J.~D.~Stasheff, \emph{Characteristic Classes}, Princeton University Press,
Princeton, NJ, 1974.

\bibitem{Smale} S.~Smale, The classification of immersions of spheres in Euclidean spaces, \emph{Ann.\ of
Math.\ (2)} \textbf{69} (1959), 327--344.

\bibitem{Theilliere} M.~Theilli\`ere, Convex integration theory without integration, \emph{Math.\ Z.}\
\textbf{300} (2022), 2737--2770.

\end{thebibliography}
\end{document}